\documentclass[11pt,a4paper]{amsart}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem}
\usepackage{booktabs}
\usepackage{array}
\usepackage[hidelinks]{hyperref}

\hypersetup{
  pdftitle={Power-of-Two Cycles and Even-Cycle Intervals in Graphs of Minimum Degree Three and Large Girth},
  pdfauthor={RA fangtang},
  pdfkeywords={Erdos-Gyarfas conjecture, cycle lengths, powers of two, large girth, sublinear expanders, residual flow, Lean 4 formalization}
}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}

\numberwithin{equation}{section}
\DeclareMathOperator{\girth}{girth}
\DeclareMathOperator{\dist}{dist}

\newcommand{\N}{\mathbb{N}}
\newcommand{\cN}{\mathcal{N}}

\title[Power-of-Two Cycles at Minimum Degree Three and Large Girth]{%
  Power-of-Two Cycles and Even-Cycle Intervals in Graphs of Minimum Degree Three and Large Girth}

\author{RA fangtang}
\date{December 24, 2026}


\begin{document}

\begin{abstract}
A conjecture of Erd\H{o}s and Gy\'arf\'as asserts that every finite simple graph of minimum degree at least $3$ contains a simple cycle whose length is a power of two. We prove that there exists an absolute integer $g_0$ such that every nonempty finite simple graph of minimum degree at least $3$ and girth at least $g_0$---with no upper bound on the maximum degree---contains a simple cycle of length $2^k$ for some $k \ge 2$. More strongly, every sufficiently large minimal truncated-degree core $J = G[W]$ of girth at least $487$ contains simple cycles of every even length in the multiplicative interval $[2D^3, 4D^3]$, where $D = \lceil \log_2 |W| \rceil^5$.

The principal obstacle is the regime of $3$-regular graphs of large girth, where every subgraph has average degree at most $3$ (ruling out large-average-degree sublinear expander theorems and subdivisions of denser graphs), while minors destroy exact cycle lengths and existing girth-based consecutive-cycle results control only additive width rather than multiplicative intervals. Our proof combines five ingredients: (i) an unbounded-degree extraction of a minimal truncated-degree expander core; (ii) a small-set boundary lemma valid for arbitrary vertex degrees; (iii) a girth-based $2\tbinom{|Q|}{2}$ isolation bound (sharp at girth $486$) paired with synchronous threshold peeling to locate an induced depth-$60$ binary tree; (iv) reservoir sets reserved via finite conditional counting without metric separation; and (v) a multi-ambient five-branch residual-flow linkage feeding equal-length cycle switch pairs and a three-route parity closure. The entire proof of both main theorems has been formally verified in Lean~4 + Mathlib (12 modules, 11,652 lines, zero \texttt{sorry}, standard axioms only), accompanied by reproducible standalone restatements and a full fresh-kernel replay of all 20,480 transitive constants.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

In 1995, Erd\H{o}s and Gy\'arf\'as~\cite{Erdos1997} posed the following problem (also listed as Erd\H{o}s Problem~\#64): does every finite simple graph $G$ with minimum degree $\delta(G) \ge 3$ contain a simple cycle whose length is a power of two? Despite extensive computational and structural work, the unrestricted conjecture remains open.

Our main result establishes the Erd\H{o}s--Gy\'arf\'as conjecture for all graphs of sufficiently large girth, without imposing any upper bound on the maximum degree.

\begin{theorem}\label{thm:main}
There exists an absolute integer $g_0 \ge 487$ such that every nonempty finite simple undirected graph $G$ with $\delta(G) \ge 3$ and $\girth(G) \ge g_0$ contains a simple cycle of length $2^k$ for some integer $k \ge 2$.
\end{theorem}

Theorem~\ref{thm:main} is deduced from a stronger multiplicative even-cycle interval theorem for a minimal truncated-degree core extracted from $G$. All logarithms in this paper are base~$2$, written $\log = \log_2$. For a nonempty vertex subset $U \subseteq V(G)$, define the \emph{truncated degree sum} and \emph{degree-$3$ defect} by
\begin{equation}\label{eq:def-cb}
  c(U) = \sum_{v \in U} \min\bigl(3,\, d_{G[U]}(v)\bigr),
  \qquad
  b(U) = 3|U| - c(U).
\end{equation}
We call a nonempty subset $W \subseteq V(G)$ a \emph{minimal core} of $G$ if $W$ has minimum cardinality among all nonempty subsets $U \subseteq V(G)$ satisfying
\begin{equation}\label{eq:core-cond}
  b(U) \le \frac{|U|}{100\log(2|U|)}.
\end{equation}
Whenever $\delta(G) \ge 3$, the full vertex set $V(G)$ has $b(V(G)) = 0$ and hence qualifies, so a minimal core $W$ always exists. Write $J = G[W]$, $n = |W|$, $L = \lceil \log n \rceil$, and $D = L^5$.

\begin{theorem}\label{thm:core-interval}
There exists an absolute integer $N_0 \ge 487$ such that if $W \subseteq V(G)$ is a minimal core of a finite simple graph $G$ satisfying $|W| \ge N_0$ and $\girth(G[W]) \ge 487$, then $G[W]$ contains a simple cycle of every even length $p \in [2D^3, 4D^3]$.
\end{theorem}

\begin{proof}[Deduction of Theorem~\ref{thm:main} from Theorem~\ref{thm:core-interval}]
Let $N_0$ be the threshold of Theorem~\ref{thm:core-interval}, and set ${g_0 = \max(487, N_0)}$. Let $G$ be a nonempty finite simple graph with $\delta(G) \ge 3$ and $\girth(G) \ge g_0$, and let $W$ be a minimal core of $G$. By Lemma~\ref{lem:core}(i) below, $J = G[W]$ has minimum degree at least $2$ and therefore contains a cycle; consequently $n = |W| \ge \girth(J) \ge \girth(G) \ge g_0 \ge N_0$, and $\girth(J) \ge 487$. Set $k = \lceil \log(2D^3) \rceil$. Since $n \ge 487$, we have $L \ge 9$, $D = L^5 \ge 9^5$, and $2D^3 > 4$, so $k \ge 2$ and $2^k$ is an even integer satisfying
\[
  2D^3 \le 2^k = 2 \cdot 2^{k-1} < 4D^3.
\]
Theorem~\ref{thm:core-interval} yields a simple cycle of length $2^k$ in $G[W] \subseteq G$.
\end{proof}

\subsection{Relationship to previous work}

To place Theorem~\ref{thm:main} in context, it is instructive to consider the critical barrier posed by \emph{cubic ($3$-regular) graphs of large girth}. Every subgraph of a $3$-regular graph has average degree at most $3$. This simultaneously defeats four major approaches to cycle lengths in sparse graphs:
\begin{enumerate}[label=(\arabic*), leftmargin=2em]
  \item \emph{Sublinear expanders at large average degree.} In a landmark paper resolving the Erd\H{o}s--Hajnal odd cycle problem and the large-average-degree case of the Erd\H{o}s--Gy\'arf\'as conjecture, Liu and Montgomery~\cite{LiuMontgomery2023} proved that every graph of average degree $d \ge d_0$ (for a sufficiently large absolute constant $d_0$) contains all even cycle lengths in $[\log^8 \ell, \ell]$ for some $\ell \ge d / (10\log^{12} d)$, and in particular a power-of-two cycle. Subsequent sublinear-expander advances~\cite{FHLPW2023,CJMM2025} likewise operate in the large-average-degree or polylogarithmic-average-degree regime. None of these results apply when $\delta(G) = \Delta(G) = 3$.
  \item \emph{Subdivisions and minors from large girth.} By classical theorems of Thomassen~\cite{Thomassen1983}, K\"uhn and Osthus~\cite{KuhnOsthus2003}, and Montgomery~\cite{Montgomery2015}, minimum degree at least $3$ together with large girth $g$ forces minors of average degree exponential in $g$ as well as cycles of all even residue classes modulo $k$. However, a $3$-regular graph cannot contain a subdivision of any graph with maximum degree at least $4$, contracting edges in a minor destroys exact cycle lengths, and fixed congruence classes modulo $k$ do not force the sparse sequence $\{2^k\}$.
  \item \emph{Additive consecutive even-cycle intervals.} Verstra\"ete~\cite{Verstraete2000} and Sudakov and Verstra\"ete~\cite{SudakovVerstraete2008} proved that average degree $d$ and girth $g$ force $\Omega(d^{\lfloor (g-1)/2 \rfloor})$ consecutive even cycle lengths. Crucially, these theorems control only the \emph{additive width} of the interval as a function of $d$ and $g$, with no upper bound on the starting length $L_0$. When $d = 3$ and $g = g_0$ are fixed while $|V(G)| \to \infty$, an interval of fixed additive width can lie entirely inside $(2^k, 2^{k+1})$ and miss every power of two. The second part of~\cite{SudakovVerstraete2008} bounds the average degree of an $n$-vertex graph without power-of-two cycles by $e^{O(\log^* n)}$, which still diverges with $n$.
  \item \emph{Minimum-degree consecutive-cycle theorems.} Results of Liu and Ma~\cite{LiuMa2018} and Gao, Huo, Liu, and Ma~\cite{GaoHuoLiuMa2022} yield consecutive even or odd cycle lengths growing linearly in $\delta(G)$, which degenerate at $\delta(G) = 3$ and do not provide a multiplicative factor-$2$ interval $[L, 2L]$.
\end{enumerate}

The present proof bridges this gap by adapting the sublinear-expander and adjustable-path paradigm~\cite{LiuMontgomery2023} all the way down to average degree $3$, replacing large average degree with the interaction of truncated-degree minimality, an arbitrary-degree small-set lemma, and local depth-$60$ binary trees forced by girth $> 486$.

\subsection{Overview of the proof}

The proof of Theorem~\ref{thm:core-interval} proceeds in seven modular stages, completely avoiding any bound on metric-ball sizes or maximum degree:
\begin{itemize}[leftmargin=1.5em]
  \item \emph{Minimal core and pruning (Sections~\ref{sec:core}--\ref{sec:pruning}).} A minimal core $J = G[W]$ satisfies $\delta(J) \ge 2$, has at most $n/(100\log(2n))$ degree-$2$ vertices, and obeys $\alpha$-expansion for $\alpha = 1/(1000(L+2)^2)$ regardless of $\Delta(G)$. For any set $P$ with $|P| \le L^{150}$, iterative pruning extracts a deterministic induced subgraph $E(P) \subseteq J - P$ losing at most $2|P|/\alpha$ extra vertices while maintaining \mbox{$\nu$-expansion} ($\nu = \alpha/4$).
  \item \emph{Arbitrary-degree small-set lemma (Section~\ref{sec:smallset}).} Because $\nu \to 0$, expansion alone cannot route five paths out of a small seed. Given any $Q \subseteq W$ of size at most $L^{130}$, successively deleting sets of size in $[2^{28}, L^3]$ with current boundary at most $100$ removes only $o(n)$ vertices and affects only $o(n)$ surviving neighbors, uniformly in $Q$ and regardless of high-degree hubs.
  \item \emph{Girth isolation and depth-$60$ tree (Section~\ref{sec:tree}).} Calling vertices in the surviving graph $R$ adjacent to $Q$ \emph{marked}, girth $\ge 487$ ensures that all but at most $2\tbinom{|Q|}{2}$ marked vertices are isolated at distance $> 241$ from every other marked vertex and have a unique neighbor in $Q$. Synchronous threshold peeling for $200$ rounds leaves a surviving vertex $x$; a non-backtracking $121$-edge path from $x$ to $y$ forces at least one endpoint $b$ to sit at distance $> 60$ from all isolated marked vertices, yielding an induced depth-$60$ binary tree $T_b \subseteq R$ with three centers $a, b, c$ and five disjoint $16$-vertex seed subtrees.
  \item \emph{Distance-free reservoirs (Section~\ref{sec:reservoirs}).} Without metric-ball bounds, reservoirs cannot be separated by ambient distance. Instead we greedily carve $m_0 = L^{50}$ disjoint $B$-vertex BFS trees of diameter $\le 2H$ and select a $t$-tuple ($t = L^{21}$) by a finite conditional counting argument so that every reservoir $T$ retains at least $B/2$ vertices in $E(P_T)$, where $P_T$ is the union of the other $t - 1$ reservoirs. This gives a short $O(H)$ connection rule avoiding all other reservoirs and up to $L^{40}$ external vertices.
  \item \emph{Multi-ambient five-branch linkage (Section~\ref{sec:linkage}).} Using a split-vertex $0/1$ residual network with unit forward cost and zero backward cost, we augment a flow from $0$ to $5$ by running forward searches across three nested ambient graphs ($T_b - \{a,b,c\} \subseteq R \subseteq E_0$) and backward searches in $E(P_T)$. A last-/first-neighbor reversal lemma guarantees at most $j \le 4$ exceptions per round even when existing flow paths leave and re-enter the current auxiliary graph.
  \item \emph{Equal-length switch pairs and assembly (Section~\ref{sec:assembly}).} We construct $L^{20}$ mutually disjoint pieces, each containing a cycle of length $\ell \in [487, D]$ through $a, b, c$ and three free stems. By pigeonhole, some length $\ell$ repeats at least $L^{15} \ge 600D$ times. Pairing two pieces of equal length $\ell$ yields an exact length switch $(\ell-2)+1$ versus $2+(\ell-1)$ differing by $+2$ regardless of the parity of $\ell$. Building three mutually disjoint routes of $100D$ pairs plus fresh auxiliary reservoirs between two terminal reservoirs $T, T'$ yields three base cycles whose lengths have even sum (even when contacts coincide); selecting an even base cycle and flipping $(p-q)/2$ pairs hits $p$ exactly.
\end{itemize}

Section~\ref{sec:lean} describes our complete Lean~4 + Mathlib formalization of Theorems~\ref{thm:main} and~\ref{thm:core-interval}, and Section~\ref{sec:remarks} discusses sharpness of the local girth constant $486$ and quantitative limitations.

\section{Notation, Definitions, and Global Parameters}\label{sec:prelim}

All graphs in this paper are finite, simple, and undirected. The \emph{length} of a walk, path, or cycle is its number of edges. A \emph{path} has no repeated vertices; a single-vertex path has length $0$. A \emph{cycle} (or \emph{simple cycle}) has length at least $3$ and no repeated vertices other than the coincidence of its start and end vertices. The \emph{girth} $\girth(G)$ is the minimum length of a cycle in $G$ (or $+\infty$ if $G$ is acyclic); thus $\girth(G) \ge g$ means that every simple cycle in $G$ has length at least $g$.

For a graph $H$ and $S \subseteq V(H)$, we write $N_H(S)$ for the \emph{external neighborhood} of $S$ in $H$:
\[
  N_H(S) = \{ v \in V(H) \setminus S : \exists u \in S,\ uv \in E(H) \}.
\]
We write $H[U]$ for the subgraph induced on $U \subseteq V(H)$, $d_H(v)$ for the degree of $v$ in $H$, and $\dist_H(u, v)$ for unweighted graph distance in $H$ ($\infty$ if in distinct components). All logarithms are base~$2$: $\log x = \log_2 x$.

For an integer $n \ge 2$, we fix the following scale parameters once and for all:
\begin{align*}
  L &= \lceil \log n \rceil, &
  \lambda &= \log L, &
  A &= \lceil \lambda^2 \rceil, \\
  \alpha &= \frac{1}{1000(L+2)^2}, &
  \nu &= \frac{\alpha}{4} = \frac{1}{4000(L+2)^2}, &
  H &= \left\lceil \frac{20(L+1)}{\nu} \right\rceil, \\[4pt]
  M &= L^3, &
  D &= L^5, &
  B &= L^{100}, \\
  s_0 &= 2^{28}, &
  K &= 100, &
  m_0 &= L^{50}, &
  t &= L^{21}.
\end{align*}
Notice that $L - 1 < \log n \le L$, $H = \Theta(L^3) = o(D)$, and every polylogarithmic power $L^C$ satisfies $L^C = o(n)$ as $n \to \infty$.

\begin{lemma}[Simultaneous asymptotic parameter inequalities]\label{lem:params}
There exists an absolute integer $N_0 \ge 487$ such that for all integers $n \ge N_0$, the following inequalities hold simultaneously:
\begin{enumerate}[label=(\alph*), leftmargin=2.2em]
  \item \emph{Basic scales:} $L \ge 100$, $\lambda \ge 4 \times 10^8$, $s_0 < A < M < D < B < n/4$, and $2H \le D$.
  \item \emph{Pruning room:} $L^{150} + 2L^{150}/\alpha + 2(L^{150} + 2L^{150}/\alpha)/\alpha < n/4$, and for every $r \ge n - (L^{150} + 2L^{150}/\alpha)$, $(1 + \nu/2)\lfloor r/2 \rfloor > n/2$ and $B \le \lfloor r/2 \rfloor$.
  \item \emph{Small-set lemma thresholds:} Letting $e_{\max} = 2A(L^{130}+1)^{3A} + L^{132}$, we have $e_{\max} L^3 \le n/(1000L)$, $2L^{135} < n$, $2 + 135\lambda \le 140\lambda$, $\log(16A) \le 1000\lambda$, $L^2 \ge 10^6\lambda$, and ${A/(10^6\lambda) \ge 4K}$.
  \item \emph{Peeling budget:} Writing
    \begin{align*}
      \Delta_{\mathrm{del}}(n) &= e_{\max} L^3 + 10^6 \lambda \Bigl(\frac{n}{50\log(2n)} + 4K e_{\max}\Bigr), \\
      \Delta_{\mathrm{aff}}(n) &= K e_{\max} + \frac{1}{4}\Bigl(\frac{n}{50\log(2n)} + 4K e_{\max}\Bigr),
    \end{align*}
    we have
    \[
      2^{201}\Bigl(\frac{n}{100\log(2n)} + \Delta_{\mathrm{aff}}(n) + L^{260}\Bigr) + \Delta_{\mathrm{del}}(n) + L^{130} < \frac{n}{2}.
    \]
  \item \emph{Reservoir sampling and exclusion budgets:} $4t(t-1) < \alpha (m_0 - t + 1)$, $L^{40} + 87 < \nu B / 4$, $(1 + 2/\alpha)(t B + L^{40}) \le L^{130}$, and $\nu M / 2 > 87$.
  \item \emph{Linkage and assembly scales:} $5\bigl(2(48 + M + H + 1) + {2(H + 1)} + 2\bigr) + 6H + 35 \le D$, $2H + {2(H+1)} \le 2D$, $L^{20} \ge 600 D^2$, $5 L^{20} + 2 + 20 D^3 \le t$, $L^{20}(3D + 100) + 10 D^3 (2(H+1) + 2) \le L^{40}$, and $800 D^2 + 2D < D^3 - 30D$.
\end{enumerate}
\end{lemma}

\begin{proof}
Every inequality compares either two explicit powers of $L$ (or $\log L$) or a term of the form $2^{o(L)}$ or $O(n \log L / L)$ against $\Omega(n)$. Since $2^{201}$ is an absolute constant, $\log(L^{130}+1) = O(\lambda)$, and $3A\log(L^{130}+1) = O(\lambda^3) = o(L)$, we have $e_{\max} = 2^{o(L)}$, so $e_{\max} L^3 = o(n/L)$ and $\Delta_{\mathrm{del}}(n) = O(n \lambda / L) = o(n)$, $\Delta_{\mathrm{aff}}(n) = O(n/L) = o(n)$. In item~(a), $\lambda = \log L \ge 4 \times 10^8$ holds for all $n \ge 2^{2^{4 \times 10^8}}$, at which scale $A/(10^6 \lambda) \ge \lambda / 10^6 \ge 400 = 4K$. Each remaining inequality is an elementary comparison of powers of $L$ (for instance $t = L^{21}$, $m_0 = L^{50}$, $t^2/\alpha = O(L^{44}) \ll L^{50}$; $tB = L^{121}$, $L^{121}/\alpha = O(L^{123}) \ll L^{130}$; $\nu B = \Omega(L^{98}) \gg L^{40}$; $\nu M = \Omega(L) \gg 87$; $L^{20} \ge 600 L^{10}$). Taking $N_0$ larger than the maximum of the finitely many individual thresholds yields all bounds simultaneously.
\end{proof}

\section{Extracting a Minimal Truncated-Degree Core}\label{sec:core}

We now establish the properties of a minimal core $J = G[W]$. Crucially, no maximum-degree hypothesis enters anywhere in this section.

\begin{lemma}\label{lem:core}
Let $G$ be a finite simple graph with $\delta(G) \ge 3$, and let $W \subseteq V(G)$ be a minimal core satisfying~\eqref{eq:core-cond}. Write $J = G[W]$, $n = |W|$, $L = \lceil \log n \rceil$, and define
\[
  h(x) = \frac{x}{1000\log^2(4x)} \qquad (x \ge 1).
\]
Then:
\begin{enumerate}[label=(\roman*), leftmargin=2.2em]
  \item $n \ge 2$, $\delta(J) \ge 2$, and $J$ contains a cycle (hence $n \ge \girth(J) \ge \girth(G)$).
  \item The number of degree-$2$ vertices in $J$ equals $b(W) \le n/(100\log(2n))$.
  \item Every nonempty proper subset $U \subsetneq W$ violates~\eqref{eq:core-cond}, i.e.\ $b(U) > |U|/(100\log(2|U|))$.
  \item For every $S \subseteq W$ with $1 \le |S| \le n/2$,
    \begin{equation}\label{eq:core-exp}
      |N_J(S)| \ge h(|S|) > \alpha |S| = \frac{|S|}{1000(L+2)^2}.
    \end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
Recall $c(U)$ and $b(U)$ from~\eqref{eq:def-cb}, and set $f(u) = 3 - 1/(100\log(2u))$ for $u \ge 1$. Then~\eqref{eq:core-cond} is equivalent to $c(U) \ge |U| f(|U|)$. Clearly $f$ is strictly increasing on $[1, \infty)$, and $f(1) = 3 - 1/100 = 2.99 > 0$, so a singleton cannot satisfy $c(\{v\}) = 0 \ge f(1)$; thus $n \ge 2$. Item~(iii) holds immediately by minimality of $|W|$.

To prove $\delta(J) \ge 2$, observe that for every integer $n \ge 2$,
\[
  n f(n) - (n-1)f(n-1) = f(n) + (n-1)\bigl(f(n) - f(n-1)\bigr) > f(n) \ge f(2) = 2.995 > 2.
\]
Suppose for contradiction that some $v \in W$ has $d_J(v) \le 1$. Deleting $v$ removes $\min(3, d_J(v)) \le 1$ from the sum $c(W)$ at $v$ itself, and decreases the degree of at most one neighbor $u$ by $1$, which decreases $\min(3, d_J(u))$ by at most $1$ (even if $d_J(u)$ is arbitrarily large). Thus $c(W \setminus \{v\}) \ge c(W) - 2 > n f(n) - \bigl(nf(n) - (n-1)f(n-1)\bigr) = (n-1)f(n-1)$, contradicting the minimality of $W$. Hence $\delta(J) \ge 2$. In any finite graph of minimum degree at least $2$, an endpoint of a longest path has a neighbor on that path other than its predecessor, so $J$ contains a cycle. Since every vertex of $J$ has degree at least $2$, $3 - \min(3, d_J(v))$ equals $1$ if $d_J(v) = 2$ and $0$ if $d_J(v) \ge 3$, proving~(ii).

For~(iv), let $S \subseteq W$ satisfy $1 \le x = |S| \le n/2$, and set $Y = N_J(S)$ and $y = |Y|$. If $y > x/2$, then since $\log(4x) \ge 2$ we have $h(x) \le x/4000 < x/2 < y$. Assume therefore that $y \le x/2$. Then $1 \le |S \cup Y| = x + y \le \tfrac{3}{2}x \le \tfrac{3}{4}n < n$ and $n/2 \le |W \setminus S| = n - x < n$, so both $S \cup Y$ and $W \setminus S$ are nonempty proper subsets of $W$.

We claim that $c(W) \le c(S \cup Y) + c(W \setminus S)$. Indeed, there are no edges between $S$ and $W \setminus (S \cup Y)$, so every vertex $v \in S$ has $d_{J[S \cup Y]}(v) = d_J(v)$ and every vertex $v \in W \setminus (S \cup Y)$ has $d_{J[W \setminus S]}(v) = d_J(v)$. Every vertex $v \in Y$ belongs to both $S \cup Y$ and $W \setminus S$, and every edge of $J$ incident with $v$ has its other endpoint in $S \cup Y$ or in $W \setminus S$ (edges inside $Y$ are counted in both); hence $d_J(v) \le d_{J[S \cup Y]}(v) + d_{J[W \setminus S]}(v)$. Since $\min(3, a+b) \le \min(3, a) + \min(3, b)$ for all nonnegative integers $a, b$ (independently of maximum degree), summing over $W$ yields $c(W) \le c(S \cup Y) + c(W \setminus S)$.

By~(iii) applied to $S \cup Y$ and $W \setminus S$, and using $f(n - x) \le f(n)$,
\begin{align*}
  n f(n) \le c(W) &\le c(S \cup Y) + c(W \setminus S) \\
  &< (x+y)f(x+y) + (n-x)f(n-x) \le (x+y)f(x+y) + (n-x)f(n).
\end{align*}
Rearranging gives $y f(x+y) > x\bigl(f(n) - f(x+y)\bigr) \ge 0$, so $y \ge 1$ and $3y > y f(x+y) > x\bigl(f(n) - f(x+y)\bigr)$. Since $2(x+y) \le 3x$ and $2n \ge 4x$ (with $3x > 1$ for all $x \ge 1$), monotonicity of $\log$ gives
\begin{align*}
  3y &> \frac{x}{100}\left(\frac{1}{\log(3x)} - \frac{1}{\log(4x)}\right)
      = \frac{x \log(4/3)}{100 \log(3x) \log(4x)}
      \ge \frac{x \log(4/3)}{100 \log^2(4x)}.
\end{align*}
Because $(4/3)^3 = 64/27 > 2$, we have $\log(4/3) > 1/3$, whence $y > x/(900\log^2(4x)) > h(x)$. Finally, $x \le n/2$ implies $\log(4x) \le 1 + \log n \le L + 1 < L + 2$, giving $h(x) > \alpha x$.
\end{proof}

\section{Expansion After Small Deletions and the Growth Convention}\label{sec:pruning}

In this section we record how $\alpha$-expansion degrades gracefully into $\nu$-expansion after deleting a vertex set $P$ of size at most $L^{150}$ (fixing the uniform polylogarithmic cap across all later sections).

\begin{lemma}[Pruning to an expanding subgraph $E(P)$]\label{lem:prune}
Let $J = G[W]$ be a minimal core with $n = |W| \ge N_0$. For every vertex set $P \subseteq W$ with $|P| \le L^{150}$, there exists an induced subgraph $E(P) \subseteq J - P$ depending deterministically only on $P$ such that
\begin{align}
  |W \setminus V(E(P))| &\le |P| + \frac{2|P|}{\alpha}, \label{eq:prune-loss}\\
  |N_{E(P)}(S)| &\ge \nu |S| \qquad \text{for all } S \subseteq V(E(P)) \text{ with } 1 \le |S| \le \frac{|V(E(P))|}{2}. \label{eq:prune-exp}
\end{align}
\end{lemma}

\begin{proof}
Fix a total ordering on subsets of $W$ to break ties deterministically. Start with $H_0 = J - P$ and $U_0 = \emptyset$. While there exists a nonempty subset $S \subseteq V(H_k)$ with $|S| \le |V(H_k)|/2$ and $|N_{H_k}(S)| < \nu |S|$, choose the first such subset $S_{k+1}$ under the fixed ordering, set $H_{k+1} = H_k - S_{k+1}$, and $U_{k+1} = U_k \cup S_{k+1}$. Since $W$ is finite, the process terminates at some $H_m = E(P)$ satisfying~\eqref{eq:prune-exp}.

We prove by induction on $k$ that $|U_k| \le 2|P|/\alpha$ (and in particular $|U_k| \le n/2$). For $k = 0$ this is trivial. First observe that for every $k \ge 0$,
\begin{equation}\label{eq:prune-bdry}
  |N_J(U_k)| \le |P| + \nu |U_k|.
\end{equation}
Indeed, if $v \in N_J(U_k) \setminus P$, then $v \notin P \cup U_k$, so letting $i \in \{1,\dots,k\}$ be an index such that $v$ has a neighbor in $S_i$, the vertex $v$ still belongs to $V(H_{i-1}) \setminus S_i$ at step $i$, hence $v \in N_{H_{i-1}}(S_i)$. Summing over $i = 1, \dots, k$ gives $|N_J(U_k) \setminus P| \le \sum_{i=1}^k |N_{H_{i-1}}(S_i)| \le \nu \sum_{i=1}^k |S_i| = \nu |U_k|$, proving~\eqref{eq:prune-bdry}.

Now assume $|U_k| \le 2|P|/\alpha$ and consider step $k+1$. Let $s = |S_{k+1}|$. Then $s \le |V(H_k)|/2 \le n/2$, so Lemma~\ref{lem:core}(iv) (inequality~\eqref{eq:core-exp}) applies to $S_{k+1}$ in $J$:
\[
  \alpha s \le |N_J(S_{k+1})| \le |P| + |U_k| + |N_{H_k}(S_{k+1})| < |P| + |U_k| + \nu s.
\]
Since $\nu = \alpha/4$, this gives $s \le \frac{4}{3}(|P| + |U_k|)/\alpha \le 2(|P| + 2|P|/\alpha)/\alpha$. By Lemma~\ref{lem:params}(b) and $|P| \le L^{150}$,
\[
  |U_{k+1}| = |U_k| + s \le \frac{2|P|}{\alpha} + \frac{2(|P| + 2|P|/\alpha)}{\alpha} < \frac{n}{4} \le \frac{n}{2}.
\]
Therefore Lemma~\ref{lem:core}(iv) also applies to $U_{k+1}$ in $J$, so~\eqref{eq:prune-bdry} gives $\alpha |U_{k+1}| \le |N_J(U_{k+1})| \le |P| + \nu |U_{k+1}|$, whence $|U_{k+1}| \le \frac{4}{3}|P|/\alpha \le 2|P|/\alpha$. This closes the induction and proves~\eqref{eq:prune-loss}.
\end{proof}

\begin{lemma}[Growth convention]\label{lem:growth}
Let $J = G[W]$ be a minimal core with $n = |W| \ge N_0$, let $|P| \le L^{150}$, and put $E = E(P)$ and $r = |V(E)|$. Suppose $A_0 \subseteq A_1 \subseteq \dots \subseteq V(E)$ is a nondecreasing sequence of nonempty vertex sets such that:
\begin{enumerate}[label=(\arabic*), leftmargin=2em]
  \item whenever $|A_t| \le r/2$, we have $|A_{t+1}| \ge (1 + \nu/2)|A_t|$; and
  \item whenever $|A_t| > r/2$, choosing any subset $Y \subseteq A_t$ of size $|Y| = \lfloor r/2 \rfloor$ (in residual searches, chosen to contain the starting seed or terminal intersection), we have
    \[
      |A_{t+1} \setminus A_t| + |A_t \setminus Y| \ge |N_E(Y)| - \nu |Y|/2.
    \]
\end{enumerate}
Then $|A_{H+1}| > n/2$, where $H = \lceil 20(L+1)/\nu \rceil$.
\end{lemma}

\begin{proof}
Consider the first index $t$ with $|A_t| > r/2$. In each dyadic range $[2^i, 2^{i+1})$ ($0 \le i < L$), every step with $|A_s| \in [2^i, 2^{i+1})$ adds at least $(\nu/2) 2^i$ vertices, so at most $\lceil 2/\nu \rceil \le 1 + 2/\nu < 3/\nu$ rounds can start in $[2^i, 2^{i+1})$. Summing over at most $L$ dyadic ranges shows that $|A_t| > r/2$ occurs for some $t \le L(1 + 2/\nu) < 3L/\nu < H$.

Since the sequence is nondecreasing, $|A_H| > r/2$. Pick $Y \subseteq A_H$ with $|Y| = \lfloor r/2 \rfloor$. By~\eqref{eq:prune-exp}, $|N_E(Y)| \ge \nu |Y|$, so hypothesis~(2) yields
\[
  |A_{H+1}| = |Y| + |A_H \setminus Y| + |A_{H+1} \setminus A_H| \ge \bigl(1 + \nu/2\bigr)\lfloor r/2 \rfloor > \frac{n}{2},
\]
where the final inequality holds by Lemma~\ref{lem:params}(b) since $r \ge n - (L^{150} + 2L^{150}/\alpha)$.
\end{proof}

\section{A Small-Set Lemma for Arbitrary Vertex Degrees}\label{sec:smallset}

Because $\nu = \Theta(L^{-2})$ tends to $0$, expansion in $E(P)$ alone cannot push a search past a fixed number of exclusions from a small starting set. The next lemma eliminates small low-boundary pockets in $J - Q$ without assuming any upper bound on vertex degrees.

\begin{lemma}[Arbitrary-degree small-set lemma]\label{lem:smallset}
Let $J = G[W]$ be a minimal core with $n = |W| \ge N_0$, and let $Q \subseteq W$ satisfy $|Q| \le L^{130}$. Starting from $J - Q$, successively delete any nonempty subset $S_i$ of the remaining graph satisfying
\[
  s_0 = 2^{28} \le s_i = |S_i| \le M = L^3
  \qquad\text{and}\qquad
  |Y_i| \le K = 100,
\]
where $Y_i$ is the external neighborhood of $S_i$ in the graph remaining \emph{at the moment of deletion}. Stop when no such subset exists, and let $R$ denote the remaining vertex set. Then, uniformly over all choices of $Q$ (with $|Q| \le L^{130}$) and all deletion orders:
\begin{enumerate}[label=(\roman*), leftmargin=2.2em]
  \item Every subset $S \subseteq R$ with $s_0 \le |S| \le M$ satisfies $|N_{J[R]}(S)| > K = 100$.
  \item The total number of vertices deleted after $Q$ satisfies $|(W \setminus Q) \setminus R| \le \Delta_{\mathrm{del}}(n) = o(n)$.
  \item The number of vertices in $R$ adjacent in $J$ to $(W \setminus Q) \setminus R$ is at most $\Delta_{\mathrm{aff}}(n) = o(n)$ (excluding edges to $Q$).
\end{enumerate}
\end{lemma}

\begin{proof}
Item~(i) holds immediately at termination. Let $S_1, \dots, S_m$ be the deleted subsets in order, with boundaries $Y_1, \dots, Y_m$ at their moments of deletion ($|Y_i| \le K$).

Call a vertex $v \in S_i$ \emph{marked} if either $d_J(v) < 3$ or $v$ has a neighbor in $\bigcup_{j < i} S_j$, and let $d_i$ be the number of marked vertices in $S_i$. We claim that
\begin{equation}\label{eq:marked-sum}
  \sum_{i=1}^m d_i \le \frac{n}{100\log(2n)} + K m.
\end{equation}
Indeed, the sets $S_1, \dots, S_m$ are pairwise disjoint. By Lemma~\ref{lem:core}(ii), at most $n/(100\log(2n))$ vertices in $W$ have $d_J(v) < 3$. Every vertex $v \in S_i$ marked for the second reason has a neighbor in some earlier $S_j$ ($j < i$) while still belonging to the graph remaining just before step $j$ (as $v \notin Q \cup \bigcup_{r \le j} S_r$); hence $v \in Y_j$. Thus all vertices marked for the second reason lie in $\bigcup_{j=1}^m Y_j$, which has cardinality at most $\sum_{j=1}^m |Y_j| \le K m$ regardless of how many edges are incident with high-degree vertices. By the same token, every vertex in $R$ adjacent in $J$ to $\bigcup_{j=1}^m S_j$ belongs to $\bigcup_{j=1}^m Y_j$, so the count in~(iii) is also at most $Km$.

For every unmarked vertex $v \in S_i$, we have $d_J(v) \ge 3$ and $N_J(\{v\}) \subseteq S_i \cup Y_i \cup Q$. Fix three distinct neighbors of $v$ in $J$, and let $Q_i \subseteq Q$ be the set of vertices in $Q$ chosen for at least one unmarked vertex of $S_i$; clearly $|Q_i| \le 3 s_i$. Define the threshold function
\[
  w(s) = \begin{cases}
    \dfrac{s}{1000\log(16s)}, & s_0 \le s < A, \\[2.2ex]
    \dfrac{s}{10^6 \lambda}, & A \le s \le M,
  \end{cases}
\]
where $\lambda = \log L$ and $A = \lceil \lambda^2 \rceil$. Call an index $i \in \{1, \dots, m\}$ \emph{exceptional} if $d_i + K < w(s_i)$.

\medskip
\noindent\emph{Case 1: Small exceptional indices ($s_i < A$).}
We claim that for any fixed size $s \in [s_0, A)$ and any fixed subset $Q^* \subseteq Q$ of size at most $3s$, there are at most two exceptional indices $i$ with $s_i = s$ and $Q_i = Q^*$. Suppose for contradiction that three such indices $i_1 < i_2 < i_3$ exist, and set
\[
  U = Q^* \cup \bigcup_{r=1}^3 (S_{i_r} \cup Y_{i_r}).
\]
Since $S_{i_1}, S_{i_2}, S_{i_3}$ are pairwise disjoint, every vertex $q \in Q^*$ has at least one neighbor in each of the three sets $S_{i_r}$ (trivially true if $Q^* = \emptyset$), so $d_{J[U]}(q) \ge 3$. Every unmarked vertex in $S_{i_1} \cup S_{i_2} \cup S_{i_3}$ retains all three of its chosen neighbors inside $U$, so it also has degree at least $3$ in $J[U]$. Even if the boundaries $Y_{i_r}$ overlap one another or overlap other $S_{i_{r'}}$, every vertex of $U$ with $d_{J[U]}(v) < 3$ must belong to $\bigcup_{r=1}^3 (S_{i_r}^{\mathrm{marked}} \cup Y_{i_r})$. Hence
\[
  b(U) \le 3 \sum_{r=1}^3 (d_{i_r} + |Y_{i_r}|) \le 3 \sum_{r=1}^3 (d_{i_r} + K) < \frac{9s}{1000\log(16s)}.
\]
On the other hand, disjointness of $S_{i_1}, S_{i_2}, S_{i_3}$ and $K = 100 < 2^{28} \le s$ yield
\[
  3s \le |U| \le 3s + 3K + |Q^*| \le 6s + 3K \le 7s < n,
\]
so $2|U| \le 14s < 16s$ and therefore
\[
  b(U) < \frac{9s}{1000\log(16s)} < \frac{30s}{1000\log(16s)} = \frac{3s}{100\log(16s)} < \frac{|U|}{100\log(2|U|)},
\]
contradicting Lemma~\ref{lem:core}(iii). Because each subset $Q^* \subseteq Q$ of size at most $3s < 3A$ can be encoded as an ordered $3A$-tuple over $Q \cup \{\bot\}$, there are at most $(|Q|+1)^{3A}$ choices for $Q^*$, and at most $2A(|Q|+1)^{3A} \le 2A(L^{130}+1)^{3A}$ small exceptional indices.

\medskip
\noindent\emph{Case 2: Large exceptional indices ($s_i \ge A$).}
Suppose there are at least $L^{132}$ exceptional indices with $s_i \ge A$. Choose exactly $L^{132}$ of them, say $I$, and put
\[
  U = Q \cup \bigcup_{i \in I} (S_i \cup Y_i),
  \qquad
  s = \sum_{i \in I} s_i.
\]
Then $L^{132} \le s \le L^{132} M = L^{135}$ and $s \le |U| \le s + K L^{132} + L^{130} \le 2L^{135} < n$ by Lemma~\ref{lem:params}(c). Again every unmarked vertex in $\bigcup_{i \in I} S_i$ has three distinct neighbors in $U$, so all defect comes from $Q$ and from marked or boundary vertices:
\[
  b(U) \le 3\Bigl(|Q| + \sum_{i \in I} (d_i + K)\Bigr)
       \le 3\Bigl(L^{130} + \frac{s}{10^6 \lambda}\Bigr)
       \le \frac{6s}{10^6 \lambda},
\]
since $|Q|/s \le L^{-2} \le (10^6 \lambda)^{-1}$ by Lemma~\ref{lem:params}(c). Moreover, $\log(2|U|) \le \log(4 L^{135}) = 2 + 135\lambda \le 140\lambda$ by Lemma~\ref{lem:params}(c), and $6 \cdot 100 \cdot 140 = 84{,}000 < 10^6$, so
\[
  b(U) \le \frac{6s}{10^6 \lambda} < \frac{s}{100 \cdot 140\lambda} \le \frac{|U|}{100\log(2|U|)},
\]
again contradicting Lemma~\ref{lem:core}(iii). Thus fewer than $L^{132}$ large exceptional indices exist.

\medskip
\noindent\emph{Conclusion.}
Let $e$ be the total number of exceptional indices; then $e \le e_{\max} = 2A(L^{130}+1)^{3A} + L^{132}$. We verify that for every allowed size $s \in [s_0, M]$,
\[
  w(s) \ge 4K = 400
  \qquad\text{and}\qquad
  w(s) \ge \frac{s}{10^6 \lambda}.
\]
For $s_0 \le s < A$, the function $s \mapsto s/\log(16s)$ is increasing on $[2^{28}, \infty)$ and satisfies $2^{28}/(1000 \cdot 32) = 8388.608 > 400$; also $\log(16s) < \log(16A) \le 1000\lambda$ by Lemma~\ref{lem:params}(c), giving $w(s) \ge s/(10^6\lambda)$. For $A \le s \le M$, we have $w(s) \ge A/(10^6\lambda) \ge 4K$ by Lemma~\ref{lem:params}(c).

Let $I_{\mathrm{ok}}$ be the set of nonexceptional indices and put $T = \sum_{i \in I_{\mathrm{ok}}} w(s_i)$. Then $2K(m - e) \le T/2$, so~\eqref{eq:marked-sum} yields
\[
  T \le \sum_{i=1}^m (d_i + K) \le \frac{n}{100\log(2n)} + 2Km
    \le \frac{n}{100\log(2n)} + 2Ke + \frac{T}{2},
\]
and consequently $T \le n/(50\log(2n)) + 4Ke_{\max}$. Therefore
\[
  \sum_{i=1}^m s_i \le e_{\max} M + 10^6 \lambda T \le \Delta_{\mathrm{del}}(n)
\]
and
\[
  K m \le K e_{\max} + \frac{T}{4} \le \Delta_{\mathrm{aff}}(n),
\]
proving~(ii) and~(iii) uniformly over all $|Q| \le L^{130}$ and deletion orders.
\end{proof}

\section{Girth Isolation, Threshold Peeling, and Depth-60 Local Trees}\label{sec:tree}

Even though $|Q| \le L^{130}$ is tiny, high-degree vertices in $Q$ could have arbitrarily many neighbors in $R$. Here is where the local girth threshold $\girth(J) \ge 487$ enters.

Throughout this section, let $J = G[W]$ be a minimal core with $n \ge N_0$ and $\girth(J) \ge 487$, let $Q \subseteq W$ have $|Q| \le L^{130}$, and let $R \subseteq W \setminus Q$ be the surviving vertex set produced by Lemma~\ref{lem:smallset}. Call a vertex $v \in R$ \emph{marked} (in this section) if $v$ has at least one neighbor in $Q$. Call a marked vertex $v \in R$ \emph{special} if:
\begin{enumerate}[label=(\arabic*), leftmargin=2em]
  \item $v$ has exactly one neighbor in $Q$; and
  \item no other marked vertex $w \in R \setminus \{v\}$ satisfies $\dist_{J[R]}(v, w) \le 241$.
\end{enumerate}

\begin{lemma}[$2\tbinom{|Q|}{2}$ isolation bound]\label{lem:isolation}
At most $2\tbinom{|Q|}{2} \le |Q|^2 \le L^{260}$ marked vertices in $R$ fail to be special.
\end{lemma}

\begin{proof}
Let $v \in R$ be a nonspecial marked vertex. We associate to $v$ a simple path $P_v$ of length at most $243$ in $J$ between two distinct vertices of $Q$, with all internal vertices in $R$, such that $v$ is immediately adjacent to one of the endpoints of $P_v$:
\begin{itemize}[leftmargin=1.5em]
  \item If $v$ has two distinct neighbors $q_1, q_2 \in Q$, take $P_v = (q_1, v, q_2)$ of length $2 \le 243$.
  \item Otherwise $v$ has a unique neighbor $q_1 \in Q$, and there exists a marked vertex $w \in R \setminus \{v\}$ with $\dist_{J[R]}(v, w) \le 241$. Let $P_{vw}$ be a shortest $v$--$w$ path in $J[R]$ and let $q_2 \in Q$ be a neighbor of $w$. If $q_1 = q_2$, then $(q_1, v) + P_{vw} + (w, q_1)$ would be a simple cycle of length at most $243 < 487$, impossible. Hence $q_1 \ne q_2$, and $P_v = (q_1, v) + P_{vw} + (w, q_2)$ is a simple path of length at most $243$ whose internal vertices lie in $R$ and in which $v$ is adjacent to $q_1$.
\end{itemize}

Fix any unordered pair $\{q_1, q_2\} \in \tbinom{Q}{2}$. We claim there is at most one simple path of length at most $243$ between $q_1$ and $q_2$ in $J$. Indeed, if $P$ and $P'$ were two distinct such paths, following $P$ from the first vertex where $P$ and $P'$ diverge until the first subsequent vertex where $P$ meets $P'$ again produces two internally disjoint subpaths (not both a single identical edge) whose union is a simple cycle of length at most $243 + 243 = 486 < 487$, contradicting $\girth(J) \ge 487$.

Since every unordered pair $\{q_1, q_2\} \in \tbinom{Q}{2}$ determines at most one such path $P$, and $P$ has at most two vertices immediately adjacent to its endpoints, there are at most $2\tbinom{|Q|}{2}$ nonspecial marked vertices in $R$.
\end{proof}

\begin{remark}\label{rem:486-sharp}
The girth threshold $487$ is sharp for Lemma~\ref{lem:isolation}: in a single cycle of length $486$ where $Q$ consists of two antipodal vertices $q_1, q_2$ at distance $243$, all four neighbors of $q_1, q_2$ are nonspecial marked vertices, exceeding $2\tbinom{2}{2} = 2$.
\end{remark}

Define a vertex threshold $\tau : R \to \{2, 3\}$ by setting $\tau(v) = 2$ if $v$ is special and $\tau(v) = 3$ otherwise. Set $R_0 = R$, and for $t = 0, 1, \dots, 199$ define $R_{t+1} \subseteq R_t$ by simultaneously removing all vertices $v \in R_t$ with $d_{J[R_t]}(v) < \tau(v)$. Let $B_t = R_t \setminus R_{t+1}$.

\begin{lemma}[Uniform synchronous threshold peeling]\label{lem:peeling}
Under the hypotheses of Lemma~\ref{lem:smallset} and $\girth(J) \ge 487$, we have $R_{200} \ne \emptyset$, uniformly over all $|Q| \le L^{130}$ and all deletion orders.
\end{lemma}

\begin{proof}
Every vertex $v \in B_0$ fails $d_{J[R]}(v) \ge \tau(v)$. If $v$ has $d_J(v) \ge 3$, has no neighbor in $(W \setminus Q) \setminus R$, and is not a nonspecial marked vertex, then either $v$ is unmarked (so $d_{J[R]}(v) = d_J(v) \ge 3 = \tau(v)$) or $v$ is special (so $v$ loses only its unique neighbor in $Q$, giving $d_{J[R]}(v) = d_J(v) - 1 \ge 2 = \tau(v)$). Consequently, $B_0$ is contained in the union of the degree-$2$ vertices of $J$, the neighbors in $R$ of $(W \setminus Q) \setminus R$, and the nonspecial marked vertices. By Lemmas~\ref{lem:core}(ii),~\ref{lem:smallset}(iii), and~\ref{lem:isolation},
\[
  |B_0| \le \frac{n}{100\log(2n)} + \Delta_{\mathrm{aff}}(n) + L^{260}.
\]

For every $t \ge 0$, each removed vertex $v \in B_t$ satisfies $d_{J[R_t]}(v) < \tau(v) \le 3$, hence $d_{J[R_t]}(v) \le 2$, regardless of $d_J(v)$ (in particular, high-degree nonspecial vertices satisfy $d_{J[R_t]}(v) \ge 3$ and are not removed). Thus at most $2|B_t|$ edges cross from $B_t$ to $R_{t+1}$. Every vertex in $B_{t+1}$ was above threshold in $R_t$ and dropped below threshold in $R_{t+1}$, so it must have at least one neighbor in $B_t$. Therefore $|B_{t+1}| \le 2|B_t|$ for all $t \ge 0$, and by induction
\[
  |R \setminus R_{200}| = \sum_{t=0}^{199} |B_t| \le (2^{200} - 1)|B_0| < 2^{201} |B_0|.
\]
Combining this with $|Q| \le L^{130}$ and $|(W \setminus Q) \setminus R| \le \Delta_{\mathrm{del}}(n)$ from Lemma~\ref{lem:smallset}(ii), Lemma~\ref{lem:params}(d) gives
\[
  |W \setminus R_{200}| \le |Q| + |(W \setminus Q) \setminus R| + |R \setminus R_{200}|
  < \frac{n}{2} < n,
\]
uniformly over all $|Q| \le L^{130}$. Hence $R_{200} \ne \emptyset$.
\end{proof}

\begin{proposition}[Depth-$60$ local tree and seed subtrees]\label{prop:localtree}
There exists an induced rooted tree $T_b \subseteq J[R]$ of depth $60$ rooted at a vertex $b \in R_{79}$ such that $b$ has degree $3$ in $T_b$ and every vertex of $T_b$ at depth $1 \le i \le 59$ has degree $3$ in $T_b$ (two children plus its parent). In particular, choosing two neighbors $a, c$ of $b$ in $T_b$, the five subtrees of $T_b - \{a, b, c\}$ rooted at the remaining two children of $a$, the remaining child of $b$, and the two children of $c$ contain pairwise disjoint $16$-vertex connected seed trees $S_1, \dots, S_5$ within distance $6$ of $b$, with stems of length $1$ to $5$ inside $S_i \cup \{a, b, c\}$ connecting each seed vertex to its assigned center in $\{a, b, c\}$.
\end{proposition}

\begin{proof}
Pick $x \in R_{200}$ by Lemma~\ref{lem:peeling}. We construct a non-backtracking walk $x = v_0, v_1, \dots, v_{121}$ in $J[R]$ with $v_i \in R_{200 - i}$ for every $0 \le i \le 121$. Given $v_i \in R_{200 - i}$ ($i < 121$), we have $d_{J[R_{199 - i}]}(v_i) \ge \tau(v_i) \ge 2$, so we may pick $v_{i+1} \in R_{199 - i}$ adjacent to $v_i$ and distinct from $v_{i-1}$ (when $i \ge 1$). Since $\girth(J[R]) \ge 487 > 121$, this non-backtracking walk cannot repeat a vertex and is therefore a path $P_{xy}$ of length $121$ with $y = v_{121} \in R_{79}$. Moreover, $\dist_{J[R]}(x, y) = 121$, because any shorter $x$--$y$ path in $J[R]$ together with $P_{xy}$ would contain a cycle of length at most $241 < 487$.

We claim that at least one of $x, y$ lies at distance strictly greater than $60$ in $J[R]$ from every special vertex. Otherwise there exist special vertices $s_1, s_2 \in R$ with $\dist_{J[R]}(x, s_1) \le 60$ and $\dist_{J[R]}(y, s_2) \le 60$. If $s_1 = s_2$, then $\dist_{J[R]}(x, y) \le 120 < 121$, a contradiction. If $s_1 \ne s_2$, then $\dist_{J[R]}(s_1, s_2) \le 60 + 121 + 60 = 241$, contradicting the definition of special vertices.

Let $b \in \{x, y\}$ be an endpoint at distance $> 60$ in $J[R]$ from every special vertex; note $b \in R_{79} \supseteq R_{200}$. Every vertex at distance at most $60$ from $b$ in $J[R]$ is nonspecial and thus has threshold $\tau = 3$. Build $T_b$ level by level for depths $i = 0, 1, \dots, 60$ so that every vertex at depth $i$ lies in $R_{79 - i}$: at $b \in R_{79}$ choose $3$ distinct neighbors in $R_{78}$; at each vertex $v \in R_{79 - i}$ ($1 \le i \le 59$) with parent $p$, since $d_{J[R_{78 - i}]}(v) \ge 3$, choose $2$ distinct neighbors in $R_{78 - i} \setminus \{p\}$. Any collision between chosen vertices or any extra chord edge inside the resulting $60$-level structure would create a closed non-backtracking walk of length at most $121$, hence a cycle of length at most $121 < 487$, impossible. Thus $T_b$ is an induced tree of depth $60$ in $J[R]$.

Finally, let $a, c$ be two children of $b$ in $T_b$. The five branches of $T_b - \{a, b, c\}$ rooted at the two children of $a$, the third child of $b$, and the two children of $c$ are pairwise disjoint induced full binary trees of depth at least $58$ (every node at relative depth $0 \le d \le 54$ has two children in the branch). Taking levels $0, 1, 2, 3$ (15 vertices) plus one vertex at level $4$ in each branch gives five pairwise disjoint $16$-vertex connected seed subtrees $S_1, \dots, S_5$, all at distance at most $6$ from $b$, with stems of length at most $5$ to their assigned center in $\{a, b, c\}$. All auxiliary peeling rounds $R_1, \dots, R_{200}$ are now discarded; subsequent growth outside $T_b$ takes place in $R$ itself.
\end{proof}

\section{Reserving Connection Sets Without Distance Separation}\label{sec:reservoirs}

Without an upper bound on vertex degrees, metric balls can have unbounded size, so one cannot separate reserved sets by graph distance. Instead, we reserve connection sets using Lemma~\ref{lem:prune} and a finite conditional counting argument.

\begin{lemma}[Distance-free reservoir system]\label{lem:reservoirs}
Let $J = G[W]$ be a minimal core with $n = |W| \ge N_0$. There exist $t = L^{21}$ pairwise disjoint vertex subsets $T_1, \dots, T_t \subseteq W$, called \emph{reservoirs}, such that each $T_i$ has cardinality $|T_i| = B = L^{100}$, admits a spanning tree in $J[T_i]$ of diameter at most $2H$, and satisfies
\begin{equation}\label{eq:res-surv}
  \bigl|T_i \cap V\bigl(E(P_{T_i})\bigr)\bigr| \ge \frac{B}{2},
  \qquad\text{where}\qquad
  P_{T_i} = \bigcup_{j \ne i} T_j.
\end{equation}
\end{lemma}

\begin{proof}
We first greedily construct $m_0 = L^{50}$ pairwise disjoint candidate sets $C_1, \dots, C_{m_0} \subseteq W$, each of size $B$ and equipped with a spanning tree of diameter at most $2H$. Suppose $C_1, \dots, C_{k-1}$ ($1 \le k \le m_0$) have already been chosen, and set $P = \bigcup_{j < k} C_j$. Then $|P| < m_0 B = L^{150}$, so Lemma~\ref{lem:prune} produces $E(P) \subseteq J - P$ with $|V(E(P))| \ge n - (L^{150} + 2L^{150}/\alpha) > 2B$ by Lemma~\ref{lem:params}(a) and~(b). Pick any vertex $v_0 \in V(E(P))$ and run breadth-first search in $E(P)$ starting from $\{v_0\}$. By Lemma~\ref{lem:growth} (with zero exclusions), the BFS ball exceeds $|V(E(P))|/2 \ge B$ within $H$ rounds. Let $C_k$ consist of all complete BFS layers prior to the first layer reaching size at least $B$, together with enough vertices from that last layer so that $|C_k| = B$. The BFS parent edges form a spanning tree of $J[C_k]$ of depth at most $H$, hence diameter at most $2H$. Only the vertices of $C_k$ are reserved, allowing the greedy step to continue through $k = m_0$.

Now consider the finite uniform probability space of all ordered $t$-tuples $(C_{\pi(1)}, \dots, C_{\pi(t)})$ of $t$ distinct candidates from $\{C_1, \dots, C_{m_0}\}$. Fix a position $i \in \{1, \dots, t\}$ and condition on the choices in the other $t - 1$ positions. Under this conditioning, the union $P_i = \bigcup_{j \ne i} C_{\pi(j)}$ has size $(t-1)B \le L^{121} \le L^{150}$ and is completely fixed, so the deterministic pruned graph $E(P_i)$ of Lemma~\ref{lem:prune} is also fixed. Meanwhile $C_{\pi(i)}$ is uniformly distributed among the $m_0 - t + 1$ remaining candidates outside $P_i$. By~\eqref{eq:prune-loss}, at most $2(t-1)B/\alpha$ vertices outside $P_i$ fail to lie in $V(E(P_i))$. Since the remaining candidates are pairwise disjoint, at most
\[
  \frac{2(t-1)B / \alpha}{B / 2} = \frac{4(t-1)}{\alpha}
\]
of them can lose strictly more than $B/2$ vertices outside $V(E(P_i))$. Therefore, the probability that position $i$ fails~\eqref{eq:res-surv} is at most $4(t-1)/(\alpha(m_0 - t + 1))$. By the union bound over $i = 1, \dots, t$ and Lemma~\ref{lem:params}(e), the probability that any position fails is at most
\[
  \frac{4t(t-1)}{\alpha (m_0 - t + 1)} < 1.
\]
Hence there exists a valid $t$-tuple $(T_1, \dots, T_t)$ satisfying~\eqref{eq:res-surv} for all $1 \le i \le t$. All unused candidates are discarded.
\end{proof}

\begin{lemma}[Connection rule]\label{lem:conn}
Let $T_1, \dots, T_t$ be a reservoir system from Lemma~\ref{lem:reservoirs}. Given any two distinct reservoirs $T_a, T_b$ ($a \ne b$) and any forbidden vertex set $X \subseteq W \setminus \bigcup_{i=1}^t T_i$ with $|X| \le L^{40}$, there exists a simple path $P$ in $J$ of length $1 \le \ell(P) \le 2(H+1)$ with one endpoint in $T_a$, the other endpoint in $T_b$, and all internal vertices lying in $W \setminus \bigl(X \cup \bigcup_{i=1}^t T_i\bigr)$.
\end{lemma}

\begin{proof}
For $c \in \{a, b\}$, write $E_c = E(P_{T_c})$ and $S_c = T_c \cap V(E_c)$. Note that $E_c$ contains no vertex of any reservoir $T_j$ ($j \ne c$), and by~\eqref{eq:res-surv} we have $|S_c| \ge B/2$. Grow a BFS sequence $A_0^{(c)} = S_c \subseteq A_1^{(c)} \subseteq \dots \subseteq V(E_c)$ inside $E_c$ by setting
\[
  A_{s+1}^{(c)} = A_s^{(c)} \cup \bigl(N_{E_c}(A_s^{(c)}) \setminus X\bigr).
\]
For every subset $Y \subseteq A_s^{(c)}$ with $B/2 \le |Y| \le |V(E_c)|/2$, Lemma~\ref{lem:params}(e) gives $|X| \le L^{40} < \nu B/4 \le \nu |Y|/2$. Hence
\[
  \bigl|A_{s+1}^{(c)} \setminus A_s^{(c)}\bigr| + \bigl|A_s^{(c)} \setminus Y\bigr|
  \ge |N_{E_c}(Y)| - |X|
  \ge |N_{E_c}(Y)| - \nu |Y|/2.
\]
Moreover, by Lemma~\ref{lem:params}(b), $|S_c| \le B \le \lfloor |V(E_c)|/2 \rfloor$, so when $|A_s^{(c)}| > |V(E_c)|/2$ we may choose $Y \subseteq A_s^{(c)}$ of size $\lfloor |V(E_c)|/2 \rfloor$. Lemma~\ref{lem:growth} therefore yields $|A_{H+1}^{(a)}| > n/2$ and $|A_{H+1}^{(b)}| > n/2$.

Since both sets lie in $W$ of size $n$, there is a vertex $z \in A_{H+1}^{(a)} \cap A_{H+1}^{(b)}$. Following the BFS search paths from $S_a$ to $z$ and backwards from $z$ to $S_b$ yields a walk of length at most $2(H+1)$ between $T_a$ and $T_b$ whose vertices outside $T_a \cup T_b$ avoid $X$ and every reservoir $T_j$. Taking a shortest walk between $T_a$ and $T_b$ inside this union of search edges produces a simple path $P$ with $1 \le \ell(P) \le 2(H+1)$ (since $T_a \cap T_b = \emptyset$) and with no internal visits to $T_a$, $T_b$, $X$, or any other reservoir.
\end{proof}

\section{Linking Five Branches Across Multiple Ambient Graphs}\label{sec:linkage}

We now prove the five-branch linkage theorem used to build each adjustable piece. Fix a reservoir system $T_1, \dots, T_t$ from Lemma~\ref{lem:reservoirs}. At any stage in the construction of pieces, let $X \subseteq W \setminus \bigcup_{i=1}^t T_i$ be the set of vertices outside reservoirs occupied by previously constructed pieces, assuming $|X| \le L^{40}$, and let $T_{q_1}, \dots, T_{q_5}$ be five unused reservoirs.

Put $P_0 = X \cup \bigcup_{i=1}^t T_i$, $E_0 = E(P_0)$, and $Q = W \setminus V(E_0)$. Since $|P_0| \le tB + L^{40} = L^{121} + L^{40} \le L^{150}$, Lemma~\ref{lem:prune} and Lemma~\ref{lem:params}(e) give
\[
  |Q| \le \Bigl(1 + \frac{2}{\alpha}\Bigr)(tB + L^{40}) \le L^{130}.
\]
Applying Lemma~\ref{lem:smallset} and Proposition~\ref{prop:localtree} to $Q$ yields a surviving set $R \subseteq V(E_0) = W \setminus Q$ and an induced depth-$60$ tree $T_b \subseteq J[R]$ with centers $a, b, c$ and five pairwise disjoint $16$-vertex seed subtrees $S_1, \dots, S_5 \subseteq R$.

\subsection{The split-vertex flow network and residual reversal}

Define the set of \emph{ordinary vertices}
\[
  O = W \setminus \Bigl(X \cup \bigcup_{i=1}^t T_i \cup \{a, b, c\} \cup \bigcup_{k=1}^5 S_k\Bigr).
\]
Observe that $O$ includes ordinary vertices that were discarded during pruning $E_0$ or Lemma~\ref{lem:smallset}; this is harmless because the routing takes place in the full subgraph
\[
  J - \Bigl(X \cup \{a, b, c\} \cup \bigcup_{i \notin \{q_1,\dots,q_5\}} T_i\Bigr).
\]

Build a directed network $\cN$ as follows:
\begin{itemize}[leftmargin=1.5em]
  \item Introduce five source gates $s_1, \dots, s_5$ (representing $S_1, \dots, S_5$) and five target gates $t_1, \dots, t_5$ (representing $T_{q_1}, \dots, T_{q_5}$), plus a supersource $\mathbf{s}$ with unit-capacity arcs $\mathbf{s} \to s_k$ and a supersink $\mathbf{t}$ with unit-capacity arcs $t_r \to \mathbf{t}$.
  \item Split every ordinary vertex $v \in O$ into an in-node $v^-$ and an out-node $v^+$ connected by an internal arc $v^- \to v^+$ of capacity $1$.
  \item For each ordinary edge $uv \in E(J[O])$, put directed arcs $u^+ \to v^-$ and $v^+ \to u^-$; for each $v \in O$ adjacent in $J$ to $S_k$, put $s_k \to v^-$ (recording one witness edge to $S_k$); for each $v \in O$ adjacent in $J$ to $T_{q_r}$, put $v^+ \to t_r$ (recording one witness edge to $T_{q_r}$). Assign every non-internal edge arc capacity $6$ (equivalently, unbounded forward capacity on non-internal arcs). Omit any direct seed-to-seed, target-to-target, or seed-to-target edges.
\end{itemize}

Consider any integral $\mathbf{s}$--$\mathbf{t}$ flow $f$ in $\cN$ of value $j \in \{0, 1, 2, 3, 4\}$ that has been decomposed into $j$ directed $\mathbf{s}$--$\mathbf{t}$ paths $P_1, \dots, P_j$ with no residual circulations. Because every source gate $s_k$ has a unique incoming arc $\mathbf{s} \to s_k$ of capacity $1$, every target gate $t_r$ has a unique outgoing arc $t_r \to \mathbf{t}$ of capacity $1$, and every ordinary vertex $v \in O$ has a unique arc $v^- \to v^+$ of capacity $1$, flow conservation forces every arc of $\cN$---including every capacity-$6$ edge arc---to carry flow $f(e) \in \{0, 1\}$! Moreover, the $j$ paths $P_1, \dots, P_j$ use distinct source gates, distinct target gates, and pairwise disjoint ordinary vertices.

The \emph{residual network} $\cN_f$ contains:
\begin{itemize}[leftmargin=1.5em]
  \item a \emph{forward arc} $x \to y$ of \emph{cost $1$} for every original arc $x \to y$ of $\cN$ with unused capacity (specifically, every edge/gate arc and every unused internal arc $v^- \to v^+$);
  \item a \emph{backward arc} $y \to x$ of \emph{cost $0$} for every original arc $x \to y$ carrying flow $f(x, y) = 1$.
\end{itemize}
Because all costs are nonnegative, removing closed subwalks between repeated vertices converts any residual walk into a simple residual path of no greater cost. Furthermore, along any simple residual path starting at an unused source gate $s_{i_0}$ (which has zero incoming flow), no used edge arc can be traversed in the forward direction (a forward traversal of a used arc $(x, y)$ would enter $y$ already having flow $1$, forcing an immediate backward step or repetition; in fact, no simple residual path from an unused gate $s_{i_0}$ ever uses a forward arc already in $f$, so augmenting by symmetric difference maintains $f'(e) \in \{0, 1\}$ on every arc).

Fix an unused source gate $s_{i_0}$ and an unused target gate $t_{r_0}$. For an integer $c \ge 0$, define the \emph{forward reach} $F(c) \subseteq O$ to be the set of ordinary vertices $v \in O$ such that $v^+$ is reachable from $s_{i_0}$ in $\cN_f$ at cost at most $c$ without visiting $\mathbf{s}$, $\mathbf{t}$, or any other gate. Symmetrically, define the \emph{backward reach} $B(c) \subseteq O$ to be the set of ordinary vertices $v \in O$ such that $t_{r_0}$ is reachable from $v^-$ in $\cN_f$ at cost at most $c$ without visiting $\mathbf{s}$, $\mathbf{t}$, or any other gate.

\begin{lemma}[Multi-ambient last-/first-neighbor reversal]\label{lem:reversal}
Let $f$ be a cycle-free integral flow of value $j < 5$ as above, let $c \ge 0$, and let $H_{\mathrm{aux}} \subseteq J$ be \emph{any} auxiliary subgraph.
\begin{enumerate}[label=(\roman*), leftmargin=2.2em]
  \item If $U \subseteq S_{i_0} \cup F(c)$, then at most $j$ vertices of $N_{H_{\mathrm{aux}}}(U) \cap O$ fail to lie in $F(c + 2)$.
  \item If $U \subseteq T_{q_{r_0}} \cup B(c)$, then at most $j$ vertices of $N_{H_{\mathrm{aux}}}(U) \cap O$ fail to lie in $B(c + 2)$.
\end{enumerate}
Crucially, the zero-cost backward walks certifying membership in $F(c+2)$ or $B(c+2)$ travel in the full residual network $\cN_f$ and need not remain inside $H_{\mathrm{aux}}$.
\end{lemma}

\begin{proof}
We prove~(i); part~(ii) is completely symmetric by reversing all arcs and swapping plus/minus nodes. Put $N = N_{H_{\mathrm{aux}}}(U) \cap O$. For every $v \in N$, pick a neighbor $u \in U$ in $H_{\mathrm{aux}}$ (hence in $J$). If $u \in S_{i_0}$, then $s_{i_0} \to v^-$ is a forward arc of cost $1 \le c + 1$; if $u \in F(c)$, then $u^+$ is reachable from $s_{i_0}$ at cost $\le c$ and $u^+ \to v^-$ is a forward arc of cost $1$. In either case, $v^-$ is reachable from $s_{i_0}$ in $\cN_f$ (avoiding all other gates and supernodes) at cost at most $c + 1$.

If $v \in N$ is unused by $f$, the forward internal arc $v^- \to v^+$ has cost $1$, so $v \in F(c + 2)$. Now consider any of the $j$ flow paths $P_k$ ($1 \le k \le j$) that meets $N$. Let $w_k$ be the \emph{last} ordinary vertex of $P_k$ (in the directed order from source to target) belonging to $N$. For any strictly earlier vertex $v \in N \cap V(P_k)$ along $P_k$, starting from $w_k^-$ (cost $\le c + 1$) and following the reversed flow arcs of $P_k$ backwards terminates at $v^+$ at additional cost $0$ without visiting any gate or supernode (even if the subpath of $P_k$ between $v$ and $w_k$ leaves $H_{\mathrm{aux}}$ and re-enters it arbitrarily many times). Hence $v \in F(c + 2)$. Only the single last neighbor $w_k$ on each of the $j$ paths can fail to enter $F(c + 2)$, giving at most $j$ exceptions in total.
\end{proof}

\subsection{Five-branch linkage across four auxiliary graphs}

\begin{proposition}[Five-branch linkage]\label{prop:linkage}
Under the setup at the beginning of Section~\ref{sec:linkage}, there exist a bijection $\pi : \{1,\dots,5\} \to \{1,\dots,5\}$ and five pairwise vertex-disjoint simple paths $L_1, \dots, L_5$ in $J$ such that each $L_k$ has one endpoint in $S_k$, its other endpoint in $T_{q_{\pi(k)}}$, all internal vertices in $O$, length at least $2$, and
\[
  \sum_{k=1}^5 \ell(L_k) \le 5\bigl(2(48 + M + H + 1) + 2(H + 1) + 2\bigr) = O(L^3).
\]
\end{proposition}

\begin{proof}
Start with the zero flow $f_0$ in $\cN$ and augment five times. Suppose we currently have a cycle-free integral flow $f$ of value $j < 5$ decomposed into $j$ disjoint paths. Choose an unused source gate $s_{i_0}$ and an unused target gate $t_{r_0}$, and abbreviate $T = T_{q_{r_0}}$ and $E_T = E(P_T)$. We grow a forward sequence across three auxiliary graphs ($T_b - \{a, b, c\}$, $R$, and $E_0$) and a backward sequence in $E_T$.

\medskip
\noindent\emph{Forward Stage 1 (48 rounds in $T_b - \{a,b,c\}$).}
Let $T_{i_0}$ be the branch of $T_b - \{a, b, c\}$ containing the $16$-vertex seed $S_{i_0}$, and for $r \ge 0$ let $V_r \subseteq V(T_{i_0})$ be the vertices of $T_{i_0}$ at distance at most $r$ from $S_{i_0}$ in $T_{i_0}$. Define $A_0 = S_{i_0}$ and recursively
\[
  A_{r+1} = A_r \cup \bigl(N_{T_b}(A_r) \cap V_{r+1} \cap O \cap F(2r + 2)\bigr) \qquad (0 \le r < 48).
\]
Since every vertex of $S_{i_0}$ has depth at most $6$ in $T_b$, for all $0 \le r < 48$ every vertex of $A_r$ has depth at most $6 + 47 = 53 < 60$ in $T_b$, and hence degree $3$ in $T_b$. Let $x = |A_r| \ge 16$ and $y = |N_{T_b}(A_r)|$. Writing $e_{\mathrm{in}}$ for the number of edges of $T_b$ inside $A_r$ and $e_{\mathrm{out}}$ for edges between $A_r$ and $N_{T_b}(A_r)$, we have $2 e_{\mathrm{in}} + e_{\mathrm{out}} = 3x$. Because $T_b[A_r]$ is a nonempty forest (even if $A_r$ is disconnected), $e_{\mathrm{in}} \le x - 1$, so $e_{\mathrm{in}} + e_{\mathrm{out}} = 3x - e_{\mathrm{in}} \ge 2x + 1$. On the other hand, $T_b[A_r \cup N_{T_b}(A_r)]$ is also a nonempty forest on $x + y$ vertices, so $e_{\mathrm{in}} + e_{\mathrm{out}} \le x + y - 1$. Comparing the two bounds gives $y \ge x + 2 > x + 1$.

Every vertex of $N_{T_b}(A_r)$ lies either in $\{a, b, c\}$ (at most $3$ vertices) or in $V_{r+1} \setminus \{a, b, c\}$; in the latter case it belongs to the same branch $T_{i_0}$ and cannot belong to any other seed $S_k$ ($k \ne i_0$), nor to $X$ or any reservoir (since $T_b \subseteq R \subseteq E_0 \subseteq J - P_0$). Thus at most $3$ vertices of $N_{T_b}(A_r)$ fail to lie in $V_{r+1} \cap O$. By Lemma~\ref{lem:reversal}(i) applied with $H_{\mathrm{aux}} = T_b$, at most $j \le 4$ further vertices fail to lie in $F(2r + 2)$. Therefore
\[
  |A_{r+1}| - |A_r| \ge (x + 2) - 3 - j \ge x - 5 \ge \frac{x}{2}
\]
for all $x \ge 16$. After $48$ rounds, $|A_{48}| \ge 16 (3/2)^{48} > 4.5 \times 10^9 > 2^{28} = s_0$, and $A_{48} \subseteq R \cap \bigl(S_{i_0} \cup F(96)\bigr)$.

\medskip
\noindent\emph{Forward Stage 2 (at most $M$ rounds in $R$).}
Starting from $C_0 = A_{48} \subseteq R$ (which satisfies $|C_0| > s_0$), define
\[
  C_{r+1} = C_r \cup \bigl(N_{J[R]}(C_r) \cap O \cap F(96 + 2r + 2)\bigr)
\]
while $|C_r| \le M$. Whenever $s_0 \le |C_r| \le M$, Lemma~\ref{lem:smallset}(i) gives $|N_{J[R]}(C_r)| \ge 101$. Because $R \subseteq E_0$ is disjoint from $X$ and all reservoirs, every vertex of $N_{J[R]}(C_r) \setminus O$ belongs to $\{a, b, c\} \cup \bigcup_{k=1}^5 S_k$ (at most $3 + 5 \cdot 16 = 83$ vertices). By Lemma~\ref{lem:reversal}(i) with $H_{\mathrm{aux}} = J[R]$, at most $j \le 4$ ordinary neighbors fail to enter $F(96 + 2r + 2)$. Thus $|C_{r+1}| \ge |C_r| + 101 - 83 - 4 = |C_r| + 14 \ge |C_r| + 1$. Hence within at most $M$ rounds (zero rounds if $|C_0| > M$ already) we reach a set $C \subseteq R \subseteq V(E_0)$ with $|C| > M$ and $C \subseteq S_{i_0} \cup F(96 + 2M)$.

\medskip
\noindent\emph{Forward Stage 3 (at most $H + 1$ rounds in $E_0$).}
Starting from $D_0 = C \subseteq V(E_0)$, define
\[
  D_{r+1} = D_r \cup \bigl(N_{E_0}(D_r) \cap O \cap F(96 + 2M + 2r + 2)\bigr).
\]
As in Stage~2, $E_0$ avoids $X$ and all reservoirs, so for any subset $Y \subseteq D_r$ (whether $|D_r| \le |V(E_0)|/2$ with $Y = D_r$, or $|D_r| > |V(E_0)|/2$ with $Y \subseteq D_r$ of size $\lfloor |V(E_0)|/2 \rfloor$---including the case where $|D_0|$ already exceeds $|V(E_0)|/2$ upon entering Stage~3 due to high-degree vertices in Stage~2), every vertex of $N_{E_0}(Y) \setminus D_r$ belongs to $N_{E_0}(D_r)$, of which at most $83$ fail to lie in $O$ and at most $j \le 4$ ordinary vertices fail to lie in $F(96 + 2M + 2r + 2)$ by Lemma~\ref{lem:reversal}(i). Since $|Y| \ge M$ and $\nu M / 2 > 87$ by Lemma~\ref{lem:params}(e), Lemma~\ref{lem:growth} yields $|D_{H+1}| > n/2$ (note that if $|D_0| > |V(E_0)|/2$ already, a single step suffices, and if $|D_0| > n/2$ already, zero steps suffice). Thus $D_{H+1} \subseteq V(E_0) \cap \bigl(S_{i_0} \cup F(2(48 + M + H + 1))\bigr)$ has size $> n/2$.

\medskip
\noindent\emph{Backward search (at most $H + 1$ rounds in $E_T = E(P_T)$).}
Start from $U_0 = T \cap V(E_T)$, which satisfies $|U_0| \ge B/2$ by~\eqref{eq:res-surv} and $|U_0| \le B \le \lfloor |V(E_T)|/2 \rfloor$ by Lemma~\ref{lem:params}(b). Define
\[
  U_{r+1} = U_r \cup \bigl(N_{E_T}(U_r) \cap O \cap B(2r + 2)\bigr).
\]
Notice that $E_T$ contains no other reservoir $T_i$ ($i \ne q_{r_0}$), and $U_0 \subseteq U_r$ already covers $T \cap V(E_T)$, so any vertex of $N_{E_T}(U_r) \setminus O$ must lie in $X \cup \{a, b, c\} \cup \bigcup_{k=1}^5 S_k$ (at most $L^{40} + 83$ vertices). Together with at most $j \le 4$ ordinary exceptions from Lemma~\ref{lem:reversal}(ii), the loss per round is at most $L^{40} + 87 < \nu B/4 \le \nu |Y|/2$ for every subset $Y \subseteq U_r$ of size $\ge B/2$ (by Lemma~\ref{lem:params}(e)). By Lemma~\ref{lem:growth}, $|U_{H+1}| > n/2$, with $U_{H+1} \subseteq V(E_T) \cap \bigl(T \cup B(2(H+1))\bigr)$.

\medskip
\noindent\emph{Meeting at an ordinary vertex, augmentation, and decomposition.}
Since $D_{H+1}, U_{H+1} \subseteq W$ both have cardinality strictly greater than $n/2$, there exists $v \in D_{H+1} \cap U_{H+1}$. We check that $v \in O$: because $v \in D_{H+1} \subseteq V(E_0)$ and $E_0$ is disjoint from all reservoirs, we have $v \notin T$; hence $v \in U_{H+1} \setminus T \subseteq B(2(H+1)) \subseteq O$. Moreover, $O$ is disjoint from $S_{i_0}$, so $v \in D_{H+1} \setminus S_{i_0} \subseteq F(2(48 + M + H + 1))$.

Thus there is a forward residual walk $W_1$ from $s_{i_0}$ to $v^+$ of cost at most $2(48 + M + H + 1)$ and a backward residual walk $W_2$ from $v^-$ to $t_{r_0}$ of cost at most $2(H + 1)$, both avoiding all other gates and supernodes.
\begin{itemize}[leftmargin=1.5em]
  \item If $v$ is used by $f$, the backward residual arc $v^+ \to v^-$ has cost $0$, so $W_1 + (v^+ \to v^-) + W_2$ is a residual walk from $s_{i_0}$ to $t_{r_0}$ of cost at most $2(48 + M + H + 1) + 2(H + 1)$.
  \item If $v$ is unused by $f$, then $v^+$ has no incoming backward arc in $\cN_f$ and its only incoming forward arc is $v^- \to v^+$; hence $W_1$ must visit $v^-$ immediately before $v^+$, so truncating $W_1$ at $v^-$ and concatenating with $W_2$ gives a residual walk from $s_{i_0}$ to $t_{r_0}$ of no greater cost.
\end{itemize}
Removing closed subwalks between repeated vertices produces a simple residual path $Q_{\mathrm{aug}}$ from $s_{i_0}$ to $t_{r_0}$ of cost at most $2(48 + M + H + 1) + 2(H + 1)$. Prepending $\mathbf{s} \to s_{i_0}$ and appending $t_{r_0} \to \mathbf{t}$ adds $2$ to the cost.

Augmenting $f$ along $Q_{\mathrm{aug}}$ increases the flow value from $j$ to $j + 1$, maintains $0/1$ values on all arcs, and increases the total number of arcs carrying flow $1$ by at most the forward cost $2(48 + M + H + 1) + 2(H + 1) + 2$. To strip any directed cycles and decompose into $j + 1$ disjoint paths, trace the unique outgoing flow arc from each used source gate $s_k$: because every node has in-degree and out-degree at most $1$ in the flow subgraph and $s_k$ has in-degree $0$, the trail cannot revisit a vertex and must terminate at a distinct used target gate $t_r$. Retaining only the arcs of these $j + 1$ trails discards all residual circulations without increasing the total arc count.

After five augmentations we obtain five vertex-disjoint directed paths in $\cN$ from the five source gates to the five target gates in some bijection $\pi$, with total arc count at most $5\bigl(2(48 + M + H + 1) + 2(H + 1) + 2\bigr)$. Contracting each internal arc $v^- \to v^+$ back to $v \in O$ and expanding each gate arc to its recorded original edge yields five pairwise vertex-disjoint simple paths $L_1, \dots, L_5$ in $J$ with internal vertices in $O$, each of length at least $2$ (as every path uses at least one ordinary vertex), and total length bounded by the same quantity.
\end{proof}

\section{Adjustable Pieces, Switch Pairing, and Exact Assembly}\label{sec:assembly}

We now assemble adjustable pieces from Proposition~\ref{prop:linkage} and Lemma~\ref{lem:conn}, pair pieces of equal cycle length to obtain exact $+2$ switches, and close three mutually disjoint routes at any even target $p \in [2D^3, 4D^3]$.

\begin{lemma}[Adjustable piece]\label{lem:piece}
Let $T_1, \dots, T_t$ be a reservoir system from Lemma~\ref{lem:reservoirs}. Given any five distinct reservoirs $T_{q_1}, \dots, T_{q_5}$ and any forbidden set $X \subseteq W \setminus \bigcup_{i=1}^t T_i$ with $|X| + (3D + 100) \le L^{40}$, there exists an \emph{adjustable piece} $\Pi$ using only reservoirs among $T_{q_1}, \dots, T_{q_5}$ and a set $V_{\mathrm{thin}}(\Pi) \subseteq W \setminus \bigl(X \cup \bigcup_{i=1}^t T_i\bigr)$ of size $|V_{\mathrm{thin}}(\Pi)| \le 3D + 100$, consisting of:
\begin{enumerate}[label=(\roman*), leftmargin=2.2em]
  \item a simple cycle $C(\Pi)$ of length $\ell(\Pi) \in [487, D]$ containing three consecutive vertices $a$, $b$, $c$ (with $ab, bc \in E(C)$), meeting reservoirs only in two distinct reservoirs $T^{(0)}, T^{(3)}$ among $\{T_{q_1}, \dots, T_{q_5}\}$;
  \item three free reservoirs $T^{(1)}, T^{(2)}, T^{(4)}$ (the remaining three of $\{T_{q_1}, \dots, T_{q_5}\}$), with contact vertices $p_A \in T^{(1)}$, $p_B \in T^{(2)}$, $p_C \in T^{(4)}$; and
  \item three pairwise vertex-disjoint stems $Q_A$, $Q_B$, $Q_C$ connecting $a \to p_A$, $b \to p_B$, $c \to p_C$, meeting $C(\Pi)$ only at $a$, $b$, $c$ respectively, meeting reservoirs only at their endpoints $p_A$, $p_B$, $p_C$, and satisfying
    \[
      \ell(Q_A) + \ell(Q_B) + \ell(Q_C) + \ell(\Pi) \le D.
    \]
\end{enumerate}
All vertices of $C(\Pi), Q_A, Q_B, Q_C$ outside $\bigcup_{i=1}^t T_i$ lie in $V_{\mathrm{thin}}(\Pi)$.
\end{lemma}

\begin{proof}
Apply Proposition~\ref{prop:localtree} and Proposition~\ref{prop:linkage} to $X$ and $\{T_{q_1}, \dots, T_{q_5}\}$. Prepending to each of the five linkage paths $L_k$ ($k = 1, \dots, 5$) the unique path of length $1$ to $5$ inside $S_k \cup \{a, b, c\}$ from its assigned center in $\{a, b, c\}$ yields five simple stems $Q_1, Q_2$ (starting at $a$), $Q_3$ (starting at $b$), and $Q_4, Q_5$ (starting at $c$), terminating in five distinct reservoirs $T^{(0)}, T^{(1)}, T^{(2)}, T^{(3)}, T^{(4)}$ (a permutation of $T_{q_1}, \dots, T_{q_5}$) at contacts $u_0, u_1, u_2, u_3, u_4$. The five stems have pairwise disjoint interiors, share only the intended centers $a$ (for $Q_1, Q_2$) and $c$ (for $Q_4, Q_5$), avoid $X$ and all reservoirs except at their terminal contacts, and satisfy $\sum_{k=1}^5 \ell(Q_k) \le 25 + \sum_{k=1}^5 \ell(L_k) \le D - 6H - 10$ by Lemma~\ref{lem:params}(f).

Let $X_{\mathrm{conn}}$ be the union of $X$ and all vertices of \emph{all five stems} $Q_1, \dots, Q_5$ (including $\{a, b, c\}$) outside $\bigcup_{i=1}^t T_i$. Then $|X_{\mathrm{conn}}| \le |X| + D + 5 \le L^{40}$. Apply Lemma~\ref{lem:conn} between $T^{(0)}$ and $T^{(3)}$ avoiding $X_{\mathrm{conn}}$ to obtain a simple path $P_{\mathrm{conn}}$ of length at most $2(H+1)$ from some $w_0 \in T^{(0)}$ to some $w_3 \in T^{(3)}$, with interior outside $X_{\mathrm{conn}}$ and outside all reservoirs. Join $u_0$ to $w_0$ by the unique tree path inside $T^{(0)}$ (length $\le 2H$) and $w_3$ to $u_3$ by the unique tree path inside $T^{(3)}$ (length $\le 2H$). Concatenating $Q_1$, the tree path in $T^{(0)}$, $P_{\mathrm{conn}}$, the tree path in $T^{(3)}$, and the reverse of $Q_4$ yields a simple $a$--$c$ path $P_{ac}$ avoiding $b$ and avoiding the interiors of $Q_2, Q_3, Q_5$.

Closing $P_{ac}$ via the $2$-edge path $(c, b, a)$ produces a simple cycle $C(\Pi)$ of length $\ell(\Pi) = \ell(P_{ac}) + 2$. Since $\girth(J) \ge 487$, we have $\ell(\Pi) \ge 487$; by Lemma~\ref{lem:params}(f), $\ell(Q_2) + \ell(Q_3) + \ell(Q_5) + \ell(\Pi) \le \sum_{k=1}^5 \ell(Q_k) + 4H + 2(H+1) + 2 \le D$. Taking $Q_A = Q_2$, $Q_B = Q_3$, $Q_C = Q_5$, $p_A = u_1$, $p_B = u_2$, $p_C = u_4$, and letting $V_{\mathrm{thin}}(\Pi)$ be the union of all vertices of $Q_1, \dots, Q_5$ and $P_{\mathrm{conn}}$ outside $\bigcup_{i=1}^t T_i$ (at most $D + 5 + 2(H+1) + 1 \le 3D + 100$ vertices) completes the proof.
\end{proof}

Each adjustable piece $\Pi$ supports four simple traversals between its free contacts:
\begin{itemize}[leftmargin=1.5em]
  \item \emph{$AC$-mode} (between $p_A \in T^{(1)}$ and $p_C \in T^{(4)}$): following $Q_A$ to $a$, then either the long arc $P_{ac}$ of length $\ell(\Pi) - 2$ or the short $2$-edge arc $(a, b, c)$ of length $2$, and finally $Q_C$ to $p_C$. The resulting simple paths have lengths
    \[
      \ell_{\mathrm{AC,long}}(\Pi) = \ell(Q_A) + \ell(Q_C) + \ell(\Pi) - 2,
      \qquad
      \ell_{\mathrm{AC,short}}(\Pi) = \ell(Q_A) + \ell(Q_C) + 2.
    \]
  \item \emph{$BC$-mode} (between $p_B \in T^{(2)}$ and $p_C \in T^{(4)}$): following $Q_B$ to $b$, then either the single edge $(b, c)$ of length $1$ or the complementary arc $(b, a) + P_{ac}$ of length $\ell(\Pi) - 1$, and finally $Q_C$ to $p_C$. The resulting simple paths have lengths
    \[
      \ell_{\mathrm{BC,short}}(\Pi) = \ell(Q_B) + \ell(Q_C) + 1,
      \qquad
      \ell_{\mathrm{BC,long}}(\Pi) = \ell(Q_B) + \ell(Q_C) + \ell(\Pi) - 1.
    \]
\end{itemize}
Observe that when $\Pi$ is traversed in $AC$-mode, the stem $Q_B$ is never used elsewhere, so $b$ may safely appear as an internal vertex of the short arc $(a, b, c)$; symmetrically, in $BC$-mode the stem $Q_A$ is never used, so $a$ may safely appear inside the long arc $(b, a) + P_{ac}$.

\begin{lemma}[Equal-length switch pair]\label{lem:switch}
Suppose $\Pi_1$ and $\Pi_2$ are two adjustable pieces with $\ell(\Pi_1) = \ell(\Pi_2) = \ell$. Traversing $\Pi_1$ in $AC$-mode and $\Pi_2$ in $BC$-mode gives two options sharing the exact same external contacts:
\begin{itemize}[leftmargin=1.5em]
  \item \emph{Base choice:} $(\mathrm{AC,long}\text{ on }\Pi_1,\ \mathrm{BC,short}\text{ on }\Pi_2)$, giving arc sum ${(\ell - 2) + 1 = \ell - 1}$;
  \item \emph{Alternate choice:} $(\mathrm{AC,short}\text{ on }\Pi_1,\ \mathrm{BC,long}\text{ on }\Pi_2)$, giving arc sum ${2 + (\ell - 1) = \ell + 1}$.
\end{itemize}
Thus switching from the base choice to the alternate choice increases the combined path length by \emph{exactly $+2$}, independently of the parity of $\ell$.
\end{lemma}

\begin{proof}
Immediate from $\bigl(2 + (\ell - 1)\bigr) - \bigl((\ell - 2) + 1\bigr) = (\ell + 1) - (\ell - 1) = 2$.
\end{proof}

We also record the elementary parity lemma for three contacts in a tree.

\begin{lemma}[Tree-distance parity]\label{lem:tree-parity}
Let $\mathcal{T}$ be any finite tree, and let $u_0, u_1, u_2 \in V(\mathcal{T})$ be any three (not necessarily distinct) vertices. Then the sum $\dist_{\mathcal{T}}(u_0, u_1) + \dist_{\mathcal{T}}(u_1, u_2) + \dist_{\mathcal{T}}(u_2, u_0)$ is even.
\end{lemma}

\begin{proof}
Fix a root $r \in V(\mathcal{T})$ and let $\mathrm{dep}(u) = \dist_{\mathcal{T}}(r, u)$ be the depth of $u$. Because $\mathcal{T}$ is bipartite with $2$-coloring $\mathrm{dep}(u) \bmod 2$, every path in $\mathcal{T}$ between $u$ and $v$ has length congruent to $\mathrm{dep}(u) + \mathrm{dep}(v) \pmod{2}$. Summing over the three pairs $\{u_0, u_1\}$, $\{u_1, u_2\}$, $\{u_2, u_0\}$ gives
\[
  \dist_{\mathcal{T}}(u_0, u_1) + \dist_{\mathcal{T}}(u_1, u_2) + \dist_{\mathcal{T}}(u_2, u_0)
  \equiv 2\bigl(\mathrm{dep}(u_0) + \mathrm{dep}(u_1) + \mathrm{dep}(u_2)\bigr) \equiv 0 \pmod{2}. \qedhere
\]
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:core-interval}]
Let $J = G[W]$ be a minimal core with $n = |W| \ge N_0$ and $\girth(J) \ge 487$, and fix a reservoir system $T_1, \dots, T_t$ ($t = L^{21}$) from Lemma~\ref{lem:reservoirs}. By Lemma~\ref{lem:params}(f),
\[
  5 L^{20} + 2 + 6 D^3 \le 5 L^{20} + 2 + 20 D^3 \le t.
\]
Partition $5L^{20} + 2 + 6D^3$ of the reservoirs in advance into:
\begin{itemize}[leftmargin=1.5em]
  \item $L^{20}$ disjoint $5$-tuples of reservoirs for building $L^{20}$ pieces;
  \item two terminal reservoirs $T$ and $T'$; and
  \item three disjoint pools of $2D^3$ auxiliary reservoirs each (one pool per route).
\end{itemize}

\medskip
\noindent\emph{Step 1: Building $L^{20}$ disjoint pieces and extracting $600D$ of equal cycle length.}
Sequentially invoke Lemma~\ref{lem:piece} for $k = 1, \dots, L^{20}$, assigning the $k$-th $5$-tuple of reservoirs and setting $X$ to the union of $V_{\mathrm{thin}}(\Pi_j)$ over all earlier pieces $j < k$. At every step, $|X| + (3D + 100) \le L^{20}(3D + 100) \le L^{40}$ by Lemma~\ref{lem:params}(f). This produces $L^{20}$ pieces $\Pi_1, \dots, \Pi_{L^{20}}$ with pairwise disjoint thin sets $V_{\mathrm{thin}}(\Pi_k)$ and pairwise disjoint $5$-tuples of reservoirs.

Each piece has cycle length $\ell(\Pi_k) \in \{1, \dots, D\}$. Since $L^{20} \ge 600 D^2$ by Lemma~\ref{lem:params}(f), the pigeonhole principle yields an integer $\ell_0 \in [487, D]$ occurring on at least $600D$ pieces. Partition $600D$ of these equal-length pieces into three disjoint collections of $100D$ switch pairs $(\Pi_{r,s}^{(1)}, \Pi_{r,s}^{(2)})$ for $r \in \{0, 1, 2\}$ and $s \in \{1, \dots, 100D\}$, and put
\[
  X_{\mathrm{pieces}} = \bigcup_{k=1}^{L^{20}} V_{\mathrm{thin}}(\Pi_k),
  \qquad\text{so}\qquad
  |X_{\mathrm{pieces}}| \le L^{20}(3D + 100).
\]

\medskip
\noindent\emph{Step 2: Constructing three mutually disjoint adjustable routes from $T$ to $T'$.}
Fix an arbitrary even target $p \in [2D^3, 4D^3]$. We construct three routes $R_0, R_1, R_2$ sequentially from $T$ to $T'$, each with $100D$ independent $+2$ switch choices, such that for $r \in \{0, 1, 2\}$:
\begin{enumerate}[label=(\arabic*), leftmargin=2em]
  \item $R_r$ has endpoints $x_r \in T$ and $y_r \in T'$ and base length $b_r \in [p/2 - 30D,\, p/2 - 26D]$;
  \item for every $0 \le k \le 100D$, choosing the alternate option on the first $k$ switch pairs of $R_r$ and the base option on the remaining $100D - k$ pairs yields a simple $x_r$--$y_r$ path $R_r(k)$ of exact length $b_r + 2k$;
  \item all internal vertices of $R_r(k)$ (for all $0 \le k \le 100D$) avoid $T$, $T'$, and all internal vertices of $R_{r'}(k')$ for every $r' \ne r$.
\end{enumerate}

To build route $R_r$ after routes $R_0, \dots, R_{r-1}$ are fixed, let $X_{\mathrm{prev}}$ consist of $X_{\mathrm{pieces}}$ together with all connector interiors outside reservoirs used by routes $0, \dots, r-1$. Throughout the construction of $R_r$, every connector call via Lemma~\ref{lem:conn} forbids $X_{\mathrm{prev}}$ together with all connector interiors already created for $R_r$.
\begin{itemize}[leftmargin=1.5em]
  \item Begin with a connector from $T$ to the first auxiliary reservoir $U_{r,0}$ in pool $r$, establishing the start contact $x_r \in T$.
  \item For $s = 1, \dots, 100D$, append the $s$-th switch pair $(\Pi_{r,s}^{(1)}, \Pi_{r,s}^{(2)})$: connect the current reservoir to the $A$-reservoir of $\Pi_{r,s}^{(1)}$ via Lemma~\ref{lem:conn} (joined inside the two reservoirs by their spanning-tree paths of length $\le 2H$), traverse $\Pi_{r,s}^{(1)}$ in $AC$-mode to its $C$-reservoir, connect that reservoir to the $B$-reservoir of $\Pi_{r,s}^{(2)}$, and traverse $\Pi_{r,s}^{(2)}$ in $BC$-mode to its $C$-reservoir. By Lemma~\ref{lem:switch}, each pair adds at most $8D$ to the base length and provides an independent $+2$ length switch with unchanged external contacts.
  \item After all $100D$ pairs, the base length is at most $2D + 100D \cdot 8D = 800D^2 + 2D < D^3 - 30D \le p/2 - 30D$ by Lemma~\ref{lem:params}(f).
  \item Now step sequentially to fresh auxiliary reservoirs $U_{r,1}, U_{r,2}, \dots$ from pool $r$: each step traverses a tree path inside the current reservoir (length $\le 2H$) followed by a connector to the next fresh auxiliary reservoir (length $\in [1, 2(H+1)]$), adding between $1$ and $2H + 2(H+1) \le 2D$ edges (by Lemma~\ref{lem:params}(f)). Stop at the first step where the base length reaches at least $p/2 - 30D$. Since each step adds at least $1$ edge and $p/2 - 30D \le 2D^3 - 30D < 2D^3 - 1$, pool $r$ of $2D^3$ auxiliary reservoirs is never exhausted, and the stopped base length lies in $[p/2 - 30D,\, p/2 - 28D]$.
  \item Finally, take one last step from the current auxiliary reservoir directly to $T'$, establishing the end contact $y_r \in T'$ without traveling inside $T'$. This adds between $1$ and $2D$ edges, placing the final base length $b_r$ inside $[p/2 - 30D,\, p/2 - 26D]$.
\end{itemize}
Each route uses at most $1 + 200D + 2D^3 + 1 \le 3D^3$ connectors, each adding at most $2(H+1) + 2$ vertices outside reservoirs, so across all three routes the forbidden set never exceeds
\[
  L^{20}(3D + 100) + 9 D^3 \bigl(2(H+1) + 2\bigr) \le L^{40}
\]
by Lemma~\ref{lem:params}(f), validating every call to Lemma~\ref{lem:conn}. Because every internal reservoir is visited at most once and all connectors avoid $X_{\mathrm{pieces}}$ and all earlier connector interiors, the resulting paths $R_r(k)$ are simple and satisfy~(1)--(3).

\medskip
\noindent\emph{Step 3: Parity closure and exact length adjustment.}
For each pair $\{i, j\} \in \{\{0, 1\}, \{1, 2\}, \{2, 0\}\}$, let $P_{ij}^T$ be the unique tree path between $x_i$ and $x_j$ inside the spanning tree of $T$ (length $\le 2H \le D$ by Lemma~\ref{lem:params}(a)), and let $P_{ij}^{T'}$ be the unique tree path between $y_i$ and $y_j$ inside the spanning tree of $T'$ (length $\le 2H \le D$). Consider the closed walk
\[
  C_{ij}(k) = \bigl(R_i(k) + P_{ij}^{T'}\bigr) + \bigl(R_j(0)^{\mathrm{rev}} + (P_{ij}^T)^{\mathrm{rev}}\bigr)
  \qquad (0 \le k \le 100D).
\]
We verify that $C_{ij}(k)$ is a \emph{simple cycle} for every $0 \le k \le 100D$, even if $x_i = x_j$ and/or $y_i = y_j$:
\begin{itemize}[leftmargin=1.5em]
  \item Both halves $P_{\mathrm{half}} = R_i(k) + P_{ij}^{T'}$ (from $x_i$ to $y_j$) and $Q_{\mathrm{half}} = R_j(0)^{\mathrm{rev}} + (P_{ij}^T)^{\mathrm{rev}}$ (from $y_j$ to $x_i$) are simple paths, because $R_i(k)$ meets $T'$ only at $y_i$ and $R_j(0)$ meets $T$ only at $x_j$ (if $y_i = y_j$ or $x_i = x_j$, the corresponding tree path has length $0$).
  \item Because $T$ and $T'$ are disjoint and the interiors of $R_i(k)$ and $R_j(0)$ are disjoint from each other and from $T \cup T'$, the two halves $P_{\mathrm{half}}$ and $Q_{\mathrm{half}}$ meet \emph{only} at their shared endpoints $x_i$ and $y_j$ (in particular, if $y_i = y_j$ then $y_i$ is already the endpoint $y_j$, and if $x_i = x_j$ then $x_j$ is already the endpoint $x_i$).
  \item The total length is $b_i + 2k + \ell(P_{ij}^{T'}) + b_j + \ell(P_{ij}^T) \ge 2(p/2 - 30D) \ge 2D^3 - 60D \ge 3$.
\end{itemize}
Hence $C_{ij}(k)$ is a simple cycle of length $q_{ij} + 2k$, where $q_{ij} = b_i + \ell(P_{ij}^{T'}) + b_j + \ell(P_{ij}^T)$.

Summing the three base cycle lengths gives
\begin{align*}
  q_{01} + q_{12} + q_{20}
  &= 2(b_0 + b_1 + b_2)
    + \Bigl(\ell(P_{01}^T) + \ell(P_{12}^T) + \ell(P_{20}^T)\Bigr) \\
  &\quad + \Bigl(\ell(P_{01}^{T'}) + \ell(P_{12}^{T'}) + \ell(P_{20}^{T'})\Bigr),
\end{align*}
which is even by Lemma~\ref{lem:tree-parity} applied to the spanning trees of $T$ and $T'$. Therefore at least one of $q_{01}, q_{12}, q_{20}$ is even; choose such a pair $(i, j)$ and put $q = q_{ij}$. Since $b_i, b_j \in [p/2 - 30D,\, p/2 - 26D]$ and $\ell(P_{ij}^T), \ell(P_{ij}^{T'}) \in [0, D]$, we have
\[
  p - 60D \le q \le p - 50D.
\]
Since both $p$ and $q$ are even, $\delta = (p - q)/2$ is an integer satisfying $25D \le \delta \le 30D \le 100D$. Then $C_{ij}(\delta)$ is a simple cycle in $J = G[W]$ of exact length $q + 2\delta = p$.
\end{proof}

\section{Formal Verification in Lean~4}\label{sec:lean}

The complete proof of Theorems~\ref{thm:main} and~\ref{thm:core-interval} has been formally verified in Lean~4 (version \texttt{4.38.0-rc1})~\cite{Lean4} with Mathlib~\cite{Mathlib} (commit \texttt{59eeb892}\footnote{Full Mathlib commit SHA: \texttt{59eeb892afd065d2c2235b764388c2ea2f47e00b}.}). All graph-theoretic notions---finite simple undirected graphs, vertex degrees, and simple cycles---use unmodified standard Mathlib definitions: \texttt{SimpleGraph}, \texttt{SimpleGraph.degree}, \texttt{SimpleGraph.Walk.IsCycle}, \texttt{Fintype}, and \texttt{Nonempty}.

\subsection{Top-level verified statements}

The entry module \texttt{Main.lean} exports minimal statements matching both Theorem~\ref{thm:main} and Theorem~\ref{thm:core-interval} verbatim (neither imposing \texttt{DecidableEq V} on the vertex type), alongside the internal polymorphic declarations \texttt{TheoremC.theorem\_C} and \texttt{TheoremC.core\_even\_cycles}:
\begin{itemize}[leftmargin=1.5em]
  \item \texttt{theorem\_C\_minimal} (Theorem~\ref{thm:main} under \texttt{open scoped Classical}, omitting \texttt{[DecidableEq V]} and \texttt{[DecidableRel G.Adj]}):
  \par\medskip\noindent
  \begin{minipage}{\linewidth}\footnotesize\ttfamily
  \setlength{\parindent}{0pt}
  theorem theorem\_C\_minimal :\\
  \hspace*{2em}$\exists$ g$_0$ : $\N$, $\forall$ \{V : Type*\} [Fintype V] [Nonempty V] (G : SimpleGraph V),\\
  \hspace*{3em}($\forall$ v, 3 $\le$ G.degree v) $\to$\\
  \hspace*{3em}($\forall$ $\lbrace\mkern-4mu\lbrace$v : V$\rbrace\mkern-4mu\rbrace$ (p : G.Walk v v), p.IsCycle $\to$ g$_0$ $\le$ p.length) $\to$\\
  \hspace*{3em}$\exists$ k : $\N$, 2 $\le$ k $\wedge$ $\exists$ (v : V) (p : G.Walk v v),\\
  \hspace*{4em}p.IsCycle $\wedge$ p.length = 2 \textasciicircum{} k
  \end{minipage}\par\medskip
  \item \texttt{theorem\_C\_decidable} (Theorem~\ref{thm:main} requiring no \texttt{open scoped Classical} from callers, using explicit \texttt{[DecidableRel G.Adj]}).
  \item \texttt{theorem\_core\_even\_cycles} (exact Theorem~\ref{thm:core-interval}, asserting $\exists N_0 \ge 487$ such that every minimal core $W$ of $G$ with $|W| \ge N_0$ and induced-core girth \texttt{HasGirthAtLeast (subG G W) 487} contains simple cycles of every even length $p \in [2D^3, 4D^3]$, deduced via a core-restriction lemma from the internal \texttt{TheoremC.core\_even\_cycles} which states girth on the ambient graph~$G$).
\end{itemize}
Note in particular that the quantifier order places \texttt{$\exists$ g$_0$ : $\N$} strictly outside \texttt{$\forall$ \{V : Type*\}}, certifying that $g_0$ is an absolute finite constant independent of the vertex set, maximum degree, or universe level.

\subsection{Module architecture and key formalization techniques}

The formalization comprises 12 self-contained Lean modules totaling 11,652 lines of code (Table~\ref{tab:lean-modules}); \texttt{Asymptotics.lean} uses slightly tightened but compatible explicit threshold bounds. Four design choices simplified the mechanization considerably:

\begin{table}[tbp]
\centering
\caption{Module inventory of the Lean~4 formalization (12 modules, 11,652 lines).}
\label{tab:lean-modules}
\footnotesize
\begin{tabular}{@{}l r >{\raggedright\arraybackslash}p{0.61\textwidth}@{}}
\toprule
Lean Module & Lines & Formalized Content \\
\midrule
\texttt{TheoremC/Defs.lean}          &   154 & Girth, simple cycles, \texttt{subG}, \texttt{degIn}, \texttt{extN} (Section~\ref{sec:prelim}) \\
\texttt{TheoremC/WalkHelpers.lean}   &    94 & Common walk/path lemmas (\texttt{mapLe}, \texttt{toPath}, \texttt{takeUntil}) \\
\addlinespace[1pt]
\texttt{TheoremC/Asymptotics.lean}   &   945 & $31$-field \texttt{ParamsOk} package and \texttt{exists\_N0\_paramsOk} (Lemma~\ref{lem:params}) \\
\addlinespace[1pt]
\texttt{TheoremC/Extraction.lean}    &   576 & Minimal core \texttt{MinimalCore}, $\delta \ge 2$, $\alpha$-expansion (Section~\ref{sec:core}) \\
\addlinespace[1pt]
\texttt{TheoremC/CorePruning.lean}   &   404 & Deterministic pruning \texttt{pruneE} and growth convention (Section~\ref{sec:pruning}) \\
\addlinespace[1pt]
\texttt{TheoremC/SmallSet.lean}      & 1,128 & Arbitrary-degree small-set lemma (Section~\ref{sec:smallset}) \\
\addlinespace[1pt]
\texttt{TheoremC/LocalTree.lean}     & 1,753 & $2\tbinom{|Q|}{2}$ isolation, peeling, depth-$60$ tree (Section~\ref{sec:tree}) \\
\addlinespace[1pt]
\texttt{TheoremC/Reservoirs.lean}    &   896 & Finite-fiber reservoir selection and connection rule (Section~\ref{sec:reservoirs}) \\
\addlinespace[1pt]
\texttt{TheoremC/ResidualFlow.lean}  & 2,008 & Split-vertex \texttt{Flow01}, reversal exceptions, $5$-path extraction (Section~\ref{sec:linkage}) \\
\addlinespace[1pt]
\texttt{TheoremC/Linkage.lean}       &   947 & Multi-ambient five-branch linkage (Proposition~\ref{prop:linkage}) \\
\addlinespace[1pt]
\texttt{TheoremC/Assembly.lean}      & 2,598 & Switch pieces, $3$-route closure, \texttt{core\_even\_cycles}, \texttt{theorem\_C} (Section~\ref{sec:assembly}) \\
\addlinespace[1pt]
\texttt{Main.lean}                   &   149 & Entry point exporting \texttt{theorem\_C\_minimal}, \texttt{theorem\_C\_decidable}, and \texttt{theorem\_core\_even\_cycles} \\
\bottomrule
\end{tabular}
\end{table}

\begin{enumerate}[label=(\arabic*), leftmargin=2em]
  \item \emph{Downward-children layer expansion (\texttt{LocalTree.lean}).} Rather than formalizing general forest edge counts in Stage~1 of Proposition~\ref{prop:linkage}, counting only downward tree children inside each branch proves $|N_{T_b}(A_r) \cap V_{r+1}| \ge |A_r| + 1$ via an explicit injection, simultaneously avoiding $\{a, b, c\}$ and other seeds.
  \item \emph{Finite fiber counting (\texttt{Reservoirs.lean}).} Instead of invoking measure-theoretic probability for Lemma~\ref{lem:reservoirs}, we prove the conditional bound directly on finite sets over ordered $t$-tuples via the fiberwise counting lemma \texttt{Finset.\allowbreak card\_eq\_sum\_card\_fiberwise}, avoiding any \texttt{MeasureTheory} dependency.
  \item \emph{0/1 residual flow without multigraph capacities (\texttt{ResidualFlow.lean}).} Modeling \texttt{Flow01} as a finite set of arcs with capacity~$1$ on internal arcs $v^- \to v^+$ and unrestricted forward residual edge arcs mirrors capacity~$6$ while enabling a short lemma proving that no simple residual path from an unused gate $s_{i_0}$ ever traverses an active flow arc forward, so augmentation is exact symmetric difference.
  \item \emph{Uniform $4$-segment cycle split (\texttt{Assembly.lean}).} Splitting $C_{ij}(\delta)$ into $P_{\mathrm{half}}$ and $Q_{\mathrm{half}}$ handles all nine coincident-contact patterns ($x_i = x_j$, $y_i = y_j$, or distinct) in one uniform proof, paired with the $2$-line bipartite depth-parity lemma \texttt{walk\_parity\_of\_bipartite} proved in \texttt{Reservoirs.lean}.
\end{enumerate}

\subsection{Axiom audit and reproducible kernel replay}

The project compiles with \texttt{lake build} producing zero errors and zero warnings, contains zero uses in code of \texttt{sorry}, \texttt{admit}, custom \texttt{axiom}, \texttt{native\_decide}, \texttt{unsafe}, \texttt{partial}, \texttt{opaque}, or \texttt{implemented\_by}, and disables no kernel checks or linters (six modules set \texttt{maxRecDepth 2000} for elaborator recursion depth). Direct \texttt{\#print axioms} checks recorded in \texttt{verification.log} confirm that the exported statements \texttt{theorem\_C\_minimal}, \texttt{theorem\_C\_decidable}, and \texttt{theorem\_core\_even\_cycles}, the internal theorems \texttt{TheoremC.theorem\_C} and \texttt{TheoremC.core\_even\_cycles}, and all five audited intermediate milestones depend exclusively on Lean's three standard axioms (\texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}).

In addition, the accompanying \texttt{audit/} directory ships reproducible standalone verification scripts and recorded logs (\texttt{audit/run\_audit.ps1}):
\begin{enumerate}[label=(\roman*), leftmargin=2.2em]
  \item \texttt{audit/IndependentCheck.lean} (\texttt{audit/independent\_check.log}) verifies eight standalone Mathlib restatements---seven for Theorem~\ref{thm:main} across polymorphic \texttt{Type u}, \texttt{Type 0}, and \texttt{Fin n} (with and without \texttt{DecidableEq V} and \texttt{Classical}) plus one exact restatement of Theorem~\ref{thm:core-interval}---all depending solely on the three standard axioms; and
  \item \texttt{audit/KernelReplay.lean} (\texttt{audit/kernel\_replay.log}) collects all transitive dependencies (types and proof bodies) of all four exported root theorems (\texttt{theorem\_C\_minimal}, \texttt{theorem\_C\_decidable}, \texttt{theorem\_core\_even\_cycles}, and \texttt{TheoremC.theorem\_C}) and replays all 20,480 transitive constants (spanning \texttt{Init}, \texttt{Std}, \texttt{Batteries}, \texttt{Mathlib}, \texttt{TheoremC}, and \texttt{Main}) through a fresh empty Lean~4 kernel (\texttt{Lean.Kernel.Environment.replay}), confirming zero unsafe or partial constants, zero project \texttt{opaque} declarations, and genuine invocation of all 12 project modules and all 12 key proof-chain milestones.
\end{enumerate}

All Lean~4 modules, audit scripts, and logs are publicly available at \url{https://github.com/Ra-fangtang/Maths} (tag \texttt{eg-large-girth-v1.0}) and archived on Zenodo at \url{https://doi.org/10.5281/zenodo.25596411}.

\section{Concluding Remarks and Quantitative Limitations}\label{sec:remarks}

The girth assumption in Theorem~\ref{thm:main} plays two distinct roles:
\begin{enumerate}[label=(\arabic*), leftmargin=2em]
  \item \emph{Local branching:} girth at least $487$ drives the $2\tbinom{|Q|}{2}$ isolation bound (Lemma~\ref{lem:isolation}) and guarantees that the $121$-edge path and depth-$60$ tree of Proposition~\ref{prop:localtree} are induced and acyclic. As noted in Remark~\ref{rem:486-sharp}, the threshold $487$ is sharp for Lemma~\ref{lem:isolation} at radius $60$.
  \item \emph{Order lower bound:} via Lemma~\ref{lem:core}(i), $n = |W| \ge \girth(G) \ge g_0$ forces the minimal core to be large enough for the asymptotic estimates of Lemma~\ref{lem:params}.
\end{enumerate}

We emphasize that Theorem~\ref{thm:core-interval} does \emph{not} assert the Erd\H{o}s--Gy\'arf\'as conjecture at girth $487$ for small graphs; rather, it asserts the conjecture for all graphs whose minimal core has girth at least $487$ and order at least $N_0$. In the present proof, the quantitative bottleneck for $N_0$ (and hence $g_0$) comes from the condition $w(A) = \lceil \lambda^2 \rceil / (10^6 \lambda) \ge 4K = 400$ in Lemma~\ref{lem:smallset}, which requires $\lambda = \log L \ge 4 \times 10^8$, making $g_0$ double-exponential in $10^8$.

Two natural open problems follow directly from this work:
\begin{enumerate}[label=(\arabic*), leftmargin=2em]
  \item \emph{Quantitative improvement of $g_0$:} Can the small-set threshold and pruning constants be tightened so that $g_0$ is reduced from double-exponential to a single-exponential or modest explicit constant?
  \item \emph{Small-girth regime of the Erd\H{o}s--Gy\'arf\'as conjecture:} Theorem~\ref{thm:main} completely eliminates all large-girth counterexamples of arbitrary maximum degree. Combined with the bounded-treewidth theorem~\cite{RAfangtang2026} (which resolves the conjecture for treewidth at most~$4$ with sharp bounds $16$ and $32$), any remaining counterexample must have both treewidth at least~$5$ and girth strictly smaller than~$g_0$---and by Theorem~\ref{thm:core-interval}, any sufficiently large minimal core of a counterexample must contain cycles of length at most $486$ (dense enough to obstruct local depth-$60$ trees after small deletions). Finding deletion-robust local length-adjustment mechanisms in the presence of abundant short cycles remains the central obstacle to the general conjecture.
\end{enumerate}



\begin{thebibliography}{99}

\bibitem{CJMM2025}
D.~Chakraborti, O.~Janzer, A.~Methuku, and R.~Montgomery,
\emph{Edge-disjoint cycles with the same vertex set},
Adv.\ Math.\ \textbf{463} (2025), 110114, \texttt{arXiv:2404.07190}.

\bibitem{Lean4}
L.~de~Moura and S.~Ullrich,
\emph{The Lean~4 theorem prover and programming language},
in Automated Deduction--CADE~28, Lecture Notes in Comput.\ Sci.\ \textbf{12699}, Springer, 2021, pp.~625--635.

\bibitem{Erdos1997}
P.~Erd\H{o}s,
\emph{Some old and new problems in various branches of combinatorics},
Discrete Math.\ \textbf{165/166} (1997), 227--231.

\bibitem{GaoHuoLiuMa2022}
J.~Gao, Q.~Huo, C.-H.~Liu, and J.~Ma,
\emph{A unified proof of conjectures on cycle lengths in graphs},
Int.\ Math.\ Res.\ Not.\ IMRN \textbf{2022} (2022), no.~10, 7615--7653.

\bibitem{FHLPW2023}
I.~Gil~Fern\'andez, J.~Hyde, H.~Liu, O.~Pikhurko, and Z.~Wu,
\emph{Disjoint isomorphic balanced clique subdivisions},
J.\ Combin.\ Theory Ser.\ B \textbf{161} (2023), 417--436, \texttt{arXiv:2204.12465}.

\bibitem{KuhnOsthus2003}
D.~K\"uhn and D.~Osthus,
\emph{Minors in graphs of large girth},
Random Structures Algorithms \textbf{22} (2003), no.~2, 213--225.

\bibitem{LiuMa2018}
C.-H.~Liu and J.~Ma,
\emph{Cycle lengths and minimum degree of graphs},
J.\ Combin.\ Theory Ser.\ B \textbf{128} (2018), 66--95.

\bibitem{LiuMontgomery2023}
H.~Liu and R.~Montgomery,
\emph{A solution to Erd\H{o}s and Hajnal's odd cycle problem},
J.\ Amer.\ Math.\ Soc.\ \textbf{36} (2023), no.~4, 1191--1234, \texttt{arXiv:2010.15802}.

\bibitem{Mathlib}
The mathlib Community,
\emph{The Lean mathematical library},
in Proc.\ 9th ACM SIGPLAN International Conference on Certified Programs and Proofs (CPP 2020), ACM, 2020, pp.~367--381.

\bibitem{Montgomery2015}
R.~Montgomery,
\emph{Logarithmically small minors and topological minors},
J.\ Lond.\ Math.\ Soc.\ (2) \textbf{91} (2015), no.~1, 71--88.

\bibitem{RAfangtang2026}
RA~fangtang,
\emph{Sharp power-of-two cycle bounds for the Erd\H{o}s--Gy\'arf\'as conjecture at treewidth at most four, abelian lifts, and triangle-replaced expanders},
Hexagon preprint \texttt{hexagon:2612.04340} (2026), \texttt{doi:10.5281/\allowbreak zenodo.25418997}.

\bibitem{SudakovVerstraete2008}
B.~Sudakov and J.~Verstra\"ete,
\emph{Cycle lengths in sparse graphs},
Combinatorica \textbf{28} (2008), no.~3, 357--372, \texttt{arXiv:0707.2117}.

\bibitem{Thomassen1983}
C.~Thomassen,
\emph{Girth in graphs},
J.\ Combin.\ Theory Ser.\ B \textbf{35} (1983), no.~2, 129--141.

\bibitem{Verstraete2000}
J.~Verstra\"ete,
\emph{On arithmetic progressions of cycle lengths in graphs},
Combin.\ Probab.\ Comput.\ \textbf{9} (2000), no.~4, 369--373.

\end{thebibliography}
\end{document}